\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings,patterns,positioning}
\definecolor{blueink}{HTML}{005F91}
\definecolor{rust}{HTML}{BA481B}
\definecolor{sea}{HTML}{00786F}
\usepackage[colorlinks=true,linkcolor=blueink,citecolor=blueink,urlcolor=blueink]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Continuous null controls and periodic finite-time stabilization in dimensions two and three},
  pdfauthor={Haibo Lu},
  pdfsubject={Nonlinear control, finite-time stabilization, periodic feedback}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\DeclareMathOperator{\co}{co}
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\numberwithin{equation}{section}

\title[Periodic finite-time stabilization in dimensions two and three]
{Continuous null controls and periodic finite-time stabilization
in dimensions two and three}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{January 4, 2027}

\begin{document}
\begin{abstract}
Coron proved that, in state dimension at least four, continuous small-time
null controls of vanishing amplitude and the strong jet accessibility
rank condition imply local finite-time stabilization by continuous
periodic feedback smooth away from zero.
We prove this implication for every smooth planar system and
every prescribed period using ordered motions on both sides of zero.
Our smooth three-dimensional counterexample satisfies both hypotheses.
It has two directly controlled coordinates and a height.
Fix any positive deadline and any vertical segment extending upwards
from zero.
Even for one starting phase, no continuous feedback vanishing at zero
can keep every solution from zero stationary and bring every
solution from the segment to zero at the deadline.
In any continuous family steering the segment to zero at that time,
with the zero member stationary and planar speed at most one almost
everywhere, two trajectories meet away from zero at the same time.
\end{abstract}
\maketitle
\enlargethispage{\baselineskip}
\section{Introduction}\label{sec:intro}

Suppose that for each $T>0$ every sufficiently small initial state
can be steered to zero in time $T$ and the control can be chosen
continuously, with small amplitude near zero. Can we use a continuous
$T$-periodic function of the \emph{current} state and time to reach
zero within time $T$ and stay there, whatever the starting phase?
Under a rank hypothesis, Coron proved this for state dimension at least four
and asked whether the dimension restriction can be removed
\cite[Theorem~1.4 and the question on p.~806]{coron95}.
We prove that the answer is yes in dimension two and no in
dimension three.

\subsection{The two requirements and the rank hypothesis}

Consider the system
\begin{equation}\label{eq:system}
  \dot X=f(X,u),\quad X\in\R^n,\quad u\in\R^m,\qquad
  f\in C^\infty(\R^n\times\R^m,\R^n),\quad f(0,0)=0 .
\end{equation}
We give the definitions of \cite[pp.~805--806]{coron95} in
our notation. Every assertion about a solution concerns every
maximal solution. A specified value at a time includes existence
at that time. For measurable controls the equation holds almost
everywhere and solutions are locally absolutely continuous.

First, the initial state may be used as a label for the entire
control on an interval.

\begin{definition}[{\cite[Definition~1.1, (1.3)--(1.4)]{coron95}}]\label{def:null}
The origin is \emph{locally reachable in small time and with small
control} if for every $T>0$ there exist $\epsilon>0$ and
$v:\R^n\to L^1((0,T),\R^m)$ such that
\begin{align}
  \|v(a)\|_\infty
    &=\operatorname*{ess\,sup}_{0<t<T}|v(a)(t)|
                                      \longrightarrow0
                                               \quad(a\to0),\label{eq:amplitude}\\
  \dot X(t)&=f(X(t),v(X(0))(t)),\quad |X(0)|<\epsilon
                               \quad\Longrightarrow\quad X(T)=0 .
                                                \label{eq:openloop}
\end{align}
It is \emph{locally continuously reachable in small time and with
small control} if in addition $v$ can be chosen continuous on
$\R^n$ for the $L^1$ norm.
\end{definition}

In the continuous version $v(0)=0$ in $L^1$ by
\eqref{eq:amplitude}. No $L^\infty$ continuity away from zero
is required. We refer to the continuous version as the
\emph{continuous null-control hypothesis}.

In the feedback problem one law must handle all starting times.

\begin{definition}[{\cite[Definition~1.2, (1.5)--(1.6)]{coron95}}]\label{def:stabilize}
The system is \emph{locally smoothly stabilizable in small time
by periodic time-varying feedback} if for every $T>0$ there are
$\epsilon>0$ and a jointly continuous
$k:\R^n\times\R\to\R^m$ such that
\[
 \begin{gathered}
 k\in C^\infty((\R^n\setminus\{0\})\times\R,\R^m),\qquad
 k(0,t)=0,\qquad k(X,t+T)=k(X,t)
 \end{gathered}
\]
for all $X,t$ in the respective identities, and the solutions
of $\dot X=f(X,k(X,t))$ satisfy
\begin{align}
  X(s)=0 &\quad\Longrightarrow\quad X(r)=0\quad\text{for all }r\ge s,
                                     && s\in\R,\label{eq:nodepart}\\
  |X(r)|<\epsilon &\quad\Longrightarrow\quad X(r+T)=0,
                                     && r\in\R.\label{eq:settle}
\end{align}
\end{definition}

In particular no solution can leave zero, even if it first reaches
zero before the prescribed deadline. The stability conclusion of
\cite[p.~805 and Lemma~2.15]{coron95} follows as well. For every
$c>0$ some $\delta>0$ guarantees $|X(r)|<c$ for all $r>s$
whenever $|X(s)|<\delta$, uniformly in $s$. Also some
$\delta_0>0$ works for all $c>0$ if the conclusion is required
only for $r>s+M$, with $M$ independent of $s$ and the solution.
One can take $\delta_0=\epsilon$ and $M=T$.
We give the time and continuation arguments in
Section~\ref{sec:compress}.

Finally we specify the Lie algebra used at the equilibrium.

\begin{definition}[{\cite[Definition~1.3, pp.~805--806]{coron95}}]\label{def:jet}
At fixed $u$ let $F_\alpha=\partial_u^\alpha f(\cdot,u)$ for
$\alpha\in\mathbb N_0^m$. Let $\mathfrak a(X,u)$ be the span of
the values at $X$ of the $F_\alpha$ with $|\alpha|\ge1$ and of
all Lie brackets of length at least two formed from the $F_\alpha$,
allowing $F_0$ in the brackets. The \emph{strong jet accessibility
rank condition} at the equilibrium is
\begin{equation}\label{eq:jet}
                           \mathfrak a(0,0)=\R^n .
\end{equation}
\end{definition}

This is the algebra of \cite[Definition~1.1, (1.3)]{coron94},
evaluated at a point. See also \cite[Definitions~2.5 and~2.7]{coron99}.
Since $F_0(0)=0$ at $u=0$,
\eqref{eq:jet} is equivalently the full rank of the Lie algebra
of all the jets there \cite[Definition~3.14, (3.38)]{book}.

\subsection{Results}

Coron's hypotheses (1.8) and (1.9) in \cite{coron95} are the
continuous null-control hypothesis and \eqref{eq:jet}.
The question on removing the dimension assumption also appears
in \cite[after Th\'eor\`eme~4.8]{toulouse}. The two remaining
dimensions are singled out in \cite[Theorem~15 and Remark~17]{cpt}
and \cite[Theorem~2.30 and Remark~2.32]{coron99}, where the
implication is conjectured to hold in both.

\begin{maintheorem}\label{thm:plane}
For $n=2$ and any $m$, every system \eqref{eq:system} satisfying
the continuous null-control hypothesis and \eqref{eq:jet} is locally
smoothly stabilizable in small time by periodic time-varying
feedback in the sense of Definition~\ref{def:stabilize}.
\end{maintheorem}

In the next dimension the failure already occurs for a system
with two directly controlled coordinates and a scalar equation
independent of the height.

\begin{maintheorem}\label{thm:space}
For $n=m=3$ there is a system
\[
          \dot p=u,\qquad \dot z=w^2+\mathcal L(p,u),
          \qquad p,u\in\R^2,\quad z,w\in\R ,
\]
satisfying the continuous null-control hypothesis and
\eqref{eq:jet}, with $\mathcal L$ smooth and all its derivatives,
including order zero, vanishing at $(0,u)$ for every $u$.
For every $T,\rho>0$ there is no continuous feedback on
$\R^3\times[0,T]$ vanishing at the origin with both of the
following properties.
\begin{enumerate}
\item Every solution from zero at time zero stays zero through $T$.
\item Every solution from $(0,b)$ at time zero, $0\le b\le\rho$,
exists through $T$ and ends at zero.
\end{enumerate}
\end{maintheorem}

Together with \cite[Theorem~1.4]{coron95} and the scalar case
in \cite[Theorem~15]{cpt}, this leaves three as the only state
dimension in which the general implication fails.
Theorem~\ref{thm:space} concerns smooth systems. Its construction
uses flat functions and gives no counterexample in the analytic
class.

\subsection{Relation to earlier results}

In \cite[Proposition~2.7 and Lemma~2.8]{coron95} the trajectories
issuing from a one-dimensional submanifold are perturbed to be
embedded at each intermediate time. In dimension three the
genericity argument gives immersion and avoidance of zero.
Injectivity compares \emph{two} points at one common time, hence
three parameters. In dimension three a transverse coincidence
can persist. Theorem~\ref{thm:space} requires more than a
coincidence for a particular open-loop choice. In the example,
for every $T,\rho>0$, every continuous family of trajectories
from $(0,b)$, $0\le b\le\rho$, to zero in time $T$, starting with
the stationary path at $b=0$ and with $|u|\le1$ a.e., has a
coincidence away from zero at a common time. For fixed $T,\rho$,
if the planar paths stay in a fixed sufficiently small neighborhood
of zero, the obstruction persists under sufficiently small terminal
errors (Proposition~\ref{prop:meeting}). Thus one can also treat
nonunique solutions by approximation.

Coron also proves the conclusion in any dimension for driftless
control-linear systems under \eqref{eq:jet}, and under both
hypotheses for a direct product with a scalar integrator
\cite[Propositions~1.5 and~1.6]{coron95}. In
Theorem~\ref{thm:space} the height cost depends on both planar
coordinates and both planar controls. Other positive results
address different stabilization requirements. Kawski's planar
result \cite{kawski} gives asymptotic stabilization, in particular
in the analytic single-input control-affine setting described in
\cite[p.~804]{coron95}. Hermes \cite{hermes} uses homogeneous
approximations for affine systems. For smooth driftless control-linear
systems, Morin, Pomet and Samson \cite[\S\S2--3, Theorem~4.9, p.~33]{mps}
assume that the control fields are homogeneous of degree $-1$ for
a common family of dilations with positive integer weights and
generate a Lie algebra of full rank at zero. Their high-frequency
oscillatory feedback gives a closed-loop field of degree zero
and global exponential decay in any degree-one homogeneous norm
for these dilations. They describe the local extension via a
controllable homogeneous approximation.
Finite-time constructions include the case of controllable
linearization \cite{ja} and homogeneous
cascades \cite{dcp}. For instance \cite[Theorem~3.2]{dcp-pre}
uses a homogeneous stabilizing function for the lower-dimensional
system and obtains small-time stability for negative homogeneity
degree. In Theorem~\ref{thm:plane} even the velocity needed in one
direction can be smaller than every power of the excursion size.

Coron also asks after \cite[Definition~1.1]{coron95} whether
analyticity suffices to pass from pointwise null controls to a
continuous choice. Marbach \cite[Definitions~4.1, 4.16 and Open
Problem~4.17]{marbach} considers this issue for analytic
single-input control-affine systems with $\|u\|_1\le T$ in the
pointwise hypothesis. For this budget Lu
\cite[Theorems~A and~B]{lu} obtains $L^1$-continuous choices
taking zero to the zero control through dimension three, and
an obstruction in dimension five. Such continuity at zero by
itself gives no bound on the essential supremum. For analytic
control-affine systems with compact convex control set containing
zero, Boarotto \cite[Theorem~A]{boarotto} assumes reachability
from rest of a ball of radius $cT^N$ in each small time $T$.
The resulting sections of the endpoint map may use a nonzero
control at the zero target. Here we assume a continuous choice
in \eqref{eq:openloop}, including \eqref{eq:amplitude}, and ask
for a law evaluated along the evolving state.

\subsection{Ideas of the proofs}

In the plane we reduce stabilization to compressing a fixed ball
to arbitrarily small size by smooth feedbacks in a fixed short
time. This allows us to work with convex combinations of velocities
on each finite stage. One coordinate can be
moved in both directions. For a prescribed motion of that coordinate
we estimate the least possible change in the other, called height.
The idea of comparing a height with a graph also occurs in
\cite[Sections~4--5]{lu} in the construction of open-loop variations.
At each point of the graph we choose a supporting slope for the
convex velocity set at zero horizontal speed. This lets us compare
travel with waiting there. The continuous null controls
supply excursions at every small level of attainable decrease.
The required excursions may alternate between the two sides of
the origin. We place an increasing
transformation of height between two ordered families of motions
on the same side. A small horizontal displacement retains the
initial label through the middle transformation.

In three dimensions we prescribe planar loops along two spirals
and the segments between them. The loops have zero total cost
but accumulate height differently in the region they traverse
in common. Subtracting a nonnegative reward gives negative net
cost on suitable loops. Scaled copies in disjoint disks give
smooth dynamics and open-loop controls of vanishing amplitude.

Consider a continuous family as in Proposition~\ref{prop:meeting},
starting with the stationary trajectory. The planar speed is at
most one a.e., the paths avoid a prescribed initial set of disks
and the terminal errors are sufficiently small. As the initial
height increases, we prove that there is a first contact with a
reward support in a finite list of the remaining disks. All rewards
in the list still vanish along the path at this parameter.
Through this first contact, a derivative inequality and the terminal
height estimate keep the paths near those with prescribed excursions.
In the coordinates of each listed disk the full costs before
subtracting rewards are small and the heights during visits closely
approximate those assigned to the corresponding passages.
We can then follow one visit as the initial height varies. We choose
the speeds on the segments so that no continuous shifts of the
travel times within the available period can prevent all equal-time
meetings.

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:compress} gives the compression criterion.
Sections~\ref{sec:plane} and~\ref{sec:cost} reduce the planar problem
to ordered excursions and estimate their costs. Sections~\ref{sec:middle}
and~\ref{sec:assembly} construct and compose the height transformations.
The example in Section~\ref{subsec:example} explains the need for
excursions on both sides of $x=0$.
The proof in three dimensions can be read independently after the
uniform estimate in Section~\ref{sec:compress}.
Section~\ref{sec:timing} proves the timing obstruction.
Sections~\ref{sec:disk} and~\ref{sec:rigidity} realize it on one
disk, and Section~\ref{sec:space} constructs the system.

\medskip\noindent\textbf{Conventions and notation.}
Norms of finite-dimensional vectors are Euclidean, $B_r$ is the
open ball of radius $r$ about zero, and $\co$ denotes convex hull.
We write $s_+=\max(s,0)$ for the positive part of a real number.
On intervals we use the absolutely continuous representatives of
$W^{1,1}$ functions. In each proof we choose local state coordinates
as indicated.

\section{Reduction to the compression of a ball}\label{sec:compress}

For smooth feedback the flow at a fixed time is injective.
We use smooth feedbacks on a sequence of intervals, with a
continuous limit at their common accumulation time.
The order of the two radii in the next definition is essential.

\begin{definition}\label{def:compress}
We say that balls can be \emph{compressed} if for every $h,b,R>0$
there is $r>0$ such that for every $d>0$ there exists
\[
 k\in C^\infty_c\big((B_R\setminus\{0\})\times(0,h),\R^m\big),
 \qquad \|k\|_\infty<b,
\]
extended by zero, for which all solutions from $\overline B_r$ at
time zero stay in $B_R$ up to time $h$ and belong to $B_d$ at time $h$.
\end{definition}

We first give the time argument, including the passage from a single
initial phase to every phase. The compactness argument is the one behind
\cite[Lemma~2.15]{coron95}.

\begin{proposition}\label{prop:compress}
Compression is equivalent to Definition~\ref{def:stabilize}.
The equivalence still holds if the smoothness requirement off zero
is omitted from that definition.
\end{proposition}

\begin{proof}
\emph{A uniform estimate.}
Suppose $V(z,t)$ is continuous, periodic in $t$, and every solution
through zero remains zero in forward time. Given $c,L>0$, a sufficiently
small initial norm guarantees existence and norm less than $c$ for the
next $L$ units of time, uniformly in the initial time. Otherwise there
are solutions with initial norms tending to zero that reach the sphere
of radius $c$ within time $L$. Here we use continuation in compact
sets. Translate the initial times into one period, stop the solutions
at first exit and extend them constantly before the start and after the
stop on a common compact interval. The bound for $V$ on the closed
cylinder gives equicontinuity. A uniformly convergent subsequence, with
convergent start and stop times, satisfies the integral equation in the
limit between those times. The limit starts at zero and reaches the
sphere, a contradiction.

\emph{From compression to feedback.}
Fix $T>0$, put $H=T/2$, and divide $[0,H)$ into successive intervals of
lengths $H2^{-j}$, $j\ge1$. First choose all the radii $r_j$ in
Definition~\ref{def:compress} using these lengths and $b_j=R_j=2^{-j}$.
On interval $j$ use $d=r_{j+1}$. Extend the resulting law
$H$-periodically. Its continuity follows from $b_j\to0$, and away from
the origin the supports are locally finite since $R_j\to0$.
In particular it is smooth there across the ends of the periods.
On each $[0,s]$, $s<H$, the field is smooth even at zero. Thus a
solution through zero stays there to the end of the period, extends
through that endpoint and stays zero in all subsequent periods.
Starting from $\overline B_{r_1}$ at phase zero, every solution exists
through each finite number of intervals. Its norm on interval $j$ is
less than $R_j$, so it extends through $H$ with value zero, by the
integral equation.

With $c=r_1$, $L=H$, the uniform estimate allows any sufficiently
small initial condition to wait for the next phase zero. The total time
is at most $2H=T$ and the law is $T$-periodic. This proves both
\eqref{eq:nodepart} and \eqref{eq:settle}. Taking $L=T$ in the estimate
also proves the asserted uniform stability. Uniform attraction follows
with time $T$.

\emph{From continuous feedback to compression.}
Use a continuous law for period $h$ satisfying all the solution
requirements of Definition~\ref{def:stabilize}. The law has norm
less than $b$ on some smaller closed cylinder about zero. Cut it off
in space inside this cylinder and inside $B_R$, keeping it unchanged
near zero. By the uniform estimate, a small closed ball of starting
points at phase zero gives solutions wholly in the unchanged region
and ending at zero. Choose the closed ball so that the solutions
stay in a compact subset of that region. Cut off also near zero
and near the two end times with widths tending to zero.
Mollify each resulting continuous law in space and time with
uniform error tending to zero and with radius small enough to
preserve compact support in the indicated open set. By continuity
and the value at zero the resulting vector fields converge in
$L^1([0,h],C^0(\overline B_R))$ to the spatially cut off field.

If solutions from this ball reach the boundary of the unchanged
region for arbitrarily fine approximations, stopped compactness gives
a limiting solution reaching that boundary, a contradiction.
Otherwise the same argument on $[0,h]$ gives uniform convergence
of the endpoints to zero. Indeed every subsequential limit of
trajectories solves the limiting equation and \emph{every} such
solution ends at zero. This argument needs no uniqueness assumption.
It gives the required smooth feedbacks.
\end{proof}

\subsection{Implementing convex combinations by state feedback}
We work locally, in smooth state coordinates fixing zero. Fix a closed
control ball $U$ about zero of radius strictly less than the prescribed
bound. Put
\[
             F(z)=\co\{f(z,u):u\in U\}.
\]
On a fixed finite interval a \emph{relaxed field} will mean a field
$V(z,t)\in F(z)$, locally Lipschitz in space and time on each of
finitely many closed time pieces, with $V(0,t)=0$. One-sided values
at the joints suffice. We need such a field only on a neighborhood
of the compact set traced out by the solutions and by zero. Convex
interpolation with $f(z,0)$ by a cutoff gives an extension. The
following version of averaging keeps the control a smooth function
of the current state.

\begin{lemma}\label{lem:relax}
Suppose that for $h,b,R$ a relaxed field as above has solutions
from a compact set $K$ staying in a compact subset of $B_R$ up to $h$.
Their trajectories can be approximated uniformly on $K\times[0,h]$
by those of smooth feedbacks as in Definition~\ref{def:compress}.
\end{lemma}

\begin{proof}
We give the approximation on a slightly larger compact cylinder in
the coordinate domain. On each time piece we may first approximate
$V$ uniformly by
\begin{equation}\label{eq:average}
       W(z,t)=\sum_{i=0}^{l}\lambda_i(z,t)f(z,u_i),
       \qquad u_0=0,\quad \lambda_i\ge0,\quad\sum_i\lambda_i=1 ,
\end{equation}
where the $u_i$ belong to $U$ and the weights are smooth with
$\lambda_0=1$ near zero and outside a compact subset of $B_R$.
Indeed, a finite convex combination at one point approximates $V$
on a neighborhood by continuity. Use a smooth partition of unity
and use $u_0$ alone near zero. We may first take $V=f(\cdot,0)$
outside a compact set by the preceding extension.

Subdivide a piece into cells $[t_j,t_j+\Delta]$. At a fixed state
$z$ divide the unit interval consecutively into subintervals of
lengths $\lambda_i(z,t_j)$. On subinterval $i$ use $u_i$, tapering
smoothly to zero within distance $\epsilon$ of its ends. More precisely,
if the endpoints are $a_i(z),b_i(z)$, multiply $u_i$ by
\[
 \chi\big((\theta-a_i(z))/\epsilon\big)
 \chi\big((b_i(z)-\theta)/\epsilon\big),
 \qquad \theta=(t-t_j)/\Delta ,
\]
where $0\le\chi\le1$ is smooth, zero up to $1/3$ and one from $1$
onwards. Sum over $i$. The supports at a given state are disjoint.
The result is smooth even for zero weights, takes values in $U$
and vanishes near cell ends. At time $t$ the argument $z$ is the
\emph{current} state. There is no stored sample of the trajectory.

At a frozen state the mean velocity differs from $W(z,t_j)$ by
$O((l+1)\epsilon)$. For fixed weights and $\epsilon$, the spatial
Lipschitz bound on the velocity is independent of $\Delta$.
Along a solution the error in replacing one cell integral by
$\Delta W(z(t_j),t_j)$ is therefore
$O((l+1)\epsilon\Delta)+O_\epsilon(\Delta^2)$.
An unfinished cell contributes $O(\Delta)$. Summing and comparing
the integral equation with that for $V$, Gronwall's inequality gives
the approximation by choosing the error of \eqref{eq:average}, then
$\epsilon$, then the mesh sufficiently small. Stopping at first exit
from a slightly larger compact neighborhood justifies all bounds
and excludes such exit. Smooth coordinate changes preserve the
feedback construction and uniform convergence on the compact sets.
\end{proof}

In particular we may concatenate a fixed finite number of relaxed
operations and approximate them together. It suffices to use a time
strictly less than $h$ if the unused time is placed at the beginning
with zero control. Since $|f(z,0)|\le C|z|$ near zero, a ball of radius
$r e^{-Ch}$ stays within radius $r$ throughout this wait, for all
sufficiently small $r$. The loss in starting radius is thus
independent of the terminal tolerance.

\section{Velocity sections in the plane}\label{sec:plane}

We now fix the time, control and state bounds $h,b_0,R$ of
Definition~\ref{def:compress}, with $n=2$. Take $U$ to be the closed
control ball of radius $b_0/2$ and $F(z)$ the corresponding velocity
hull from Section~\ref{sec:compress}. We reduce the construction of
a relaxed field to a scalar equation along a prescribed horizontal
motion. All coordinate neighborhoods and constants may depend on
the three bounds.

\subsection{Choosing the horizontal direction}

The closed cone generated by $F(0)$ contains a line. Indeed, otherwise
there is a unit vector $\ell$ and a $\kappa>0$ such that
$\ell\cdot f(0,u)\ge\kappa |f(0,u)|$ for all $u\in U$.
This follows by separating zero from the convex hull of the intersection
of the cone with the unit sphere. If the cone is zero, take any $\ell$.
For a trajectory from $a\ell$, $a>0$, on a short interval of length
$\tau$, set $I=\int_0^\tau|f(0,u(t))|\dd t$. With $C$ a common local
Lipschitz bound in the state, we have
\[
 \sup|z|\le e^{C\tau}(a+I),\qquad
 \ell\cdot z(\tau)\ge a+\kappa I-C\tau e^{C\tau}(a+I)>0 .
\]
All trajectories with values of the control in $U$ stay in the
coordinate neighborhood for $a,\tau$ small. This contradicts
Definition~\ref{def:null}.

If $0$ is interior to $F(0)$, a fixed velocity ball
$\overline B_c$ remains in $F(z)$ near zero, as is seen by comparing
support functions. For $\delta>0$ the relaxed field
\[
                -\frac{c z}{\max(|z|,\delta)}
\]
takes a fixed sufficiently small ball into $\overline B_\delta$
in time $h$. Thus Lemma~\ref{lem:relax} gives compression.
This argument also covers $n=1$, since in that dimension the
presence of a line implies $0\in\operatorname{int}F(0)$.

Otherwise the closed cone is a line or a half-plane. Take its lineality
space as the horizontal axis. There are actual horizontal components
of both signs. For a half-plane take the vertical coordinate positive
on its interior. For a line, straighten the nonvanishing field
corresponding to one fixed control with positive horizontal component.
Use its integral curve through zero for the horizontal axis. Write the
transformed system as
\[
             \dot x=g(x,y,u),\qquad \dot y=q(x,y,u).
\]
In either case we have an integer $p\ge0$ such that
\begin{equation}\label{eq:pjet}
 q(x,0,u)=c(u)x^p+O(|x|^{p+1}),\qquad d(u)=g(0,0,u)
 \qquad(u\in U),
\end{equation}
uniformly, with $c$ not identically zero. For the half-plane take
$p=0$ and use $x^0=1$ throughout. For a line take the first nonzero
order, necessarily positive. To see that this order exists, suppose
all the derivatives of $q(x,0,u)$ in $x$ vanish at zero for every
$u\in U$. The vanishing then persists under differentiation in $u$
at $u=0$.
The Taylor series of every control jet has vertical component divisible
by $y$. The same holds for any bracket of two such series, by the
product rule. All their values at zero are horizontal, contrary to
\eqref{eq:jet}. This is the only use of the rank hypothesis in the
planar proof.

For small $b>0$ and $|v|\le 2b$, the interval of relaxed vertical
velocities at horizontal velocity $v$ is
\[
 [L(x,y,v),P(x,y,v)]
 =\{w:(v,w)\in\co\{(g,q)(x,y,u):u\in U\}\}.
\]
We take the horizontal range to contain $[-4b,4b]$ throughout a
small rectangle. A \emph{section} is a function $W$ with $L\le W\le P$.
The following elementary properties will be used also when the
extremum defining $L$ changes from one control to another.

\begin{lemma}\label{lem:sections}
The functions $L,P$ are Lipschitz on the indicated compact sets, with
$L$ convex and $P$ concave in $v$. Each can be approximated uniformly
there by smooth sections. Let $[c_-,c_+]$ be the vertical section at
horizontal velocity zero of
\[
              \co\{(d(u),c(u)):u\in U\}.
\]
This interval contains a nonzero number. Each of its points is a limit
of coefficients $c_*$ of smooth sections $W$ satisfying
\begin{equation}\label{eq:section-jet}
        W(x,0,v)=x^p(c_*+O(|x|+|v|))
\end{equation}
on a possibly smaller neighborhood of zero. Also, for $p$ even,
\[
        L(x,0,0)=c_- |x|^p+O(|x|^{p+1}).
\]
\end{lemma}

\begin{proof}
The velocity hulls are Lipschitz in the state for the Hausdorff
distance. A horizontal error $\delta$ at the desired section can be
corrected by mixing in a fraction at most $|\delta|/(2b)$ of a
velocity on the appropriate side. This proves the Lipschitz assertions. Convexity gives the
two assertions about $v$. For smooth approximation, at each point
choose an extremizing finite combination. Mix a small amount of a
second combination, of the same horizontal velocity, using two
controls with strictly bracketing horizontal velocities. Varying
the weights of this pair with fixed sum gives the exact horizontal
velocity smoothly nearby, with positive weights. Local approximation
and a finite smooth partition of unity give the desired sections.

In the half-plane case there is a positive vertical velocity in the
hull at horizontal velocity zero, and the zero input gives $c_-=0$.
In the line case, one point of the coefficient hull is $(d_*,0)$
with $d_*>0$ by straightening. If its section at zero consisted of
zero alone, combining with this point would give $c(u)=0$ for
$d(u)<0$. Combining in turn with a point on the negative horizontal
axis would give $c(u)=0$ for all $u$. This contradicts \eqref{eq:pjet}.
Applying the same bracketing construction at zero proves
\eqref{eq:section-jet}. Finally, divide the vertical velocities at
$(x,0)$ by $|x|^p$ for $x\ne0$ and $p$ even. The resulting hull
differs from the coefficient hull by $O(|x|)$ in Hausdorff distance,
so the horizontal correction argument proves the last formula.
\end{proof}

\subsection{Ordered horizontal motions}\label{subsec:ordered}

For a path $X$ and a section $W$ we use the scalar equation
\begin{equation}\label{eq:height}
      \dot Y=W(X,Y,\dot X),\qquad Y(0)=a .
\end{equation}
For Lipschitz $W$ its solutions depend continuously, uniformly in
time, on $(X,a)$ in $W^{1,1}\times\R$, provided $|\dot X|\le 2b$
and all states stay in the rectangle. This follows by Gronwall's
inequality and the embedding of $W^{1,1}$ into $C^0$ on an interval.
All the motions below take place in a fixed smaller rectangle.
Indeed velocities are bounded, and we may take the total working
time and all starting states sufficiently small.

We shall use continuous families $s\mapsto X_s$ in $W^{1,1}(0,H)$
on compact parameter intervals about zero, with $|\dot X_s|\le b/2$,
\[
    X_s(0)=X_s(H)=0,\qquad X_0=0 .
\]
We call the family ordered if the functions $s\mapsto X_s(t)$ are
all nondecreasing, or all nonincreasing. In either case we can
approximate it uniformly in $W^{1,1}$ by a smooth family of the same
order and with the same endpoint values and $|\dot X_s|<b$. First
open a small interval about $s=0$ on which the paths are zero by
an order-preserving change of parameter close to the identity.
For small $\zeta>0$ rescale time linearly onto
$[\zeta,H-\zeta]$ and extend each path by zero in time. Beyond
each parameter endpoint repeat the path at that endpoint. Convolve
in both variables with nonnegative smooth kernels of sufficiently
small support, using a time radius less than $\zeta$.
The approximations are uniform by compactness in $W^{1,1}$.
If the paths already vanish on an interval of parameters about
zero, convolution in the parameter retains this property on any
strictly smaller interval.

The next lemma explains why pointwise order suffices even when the
terminal heights are far from monotone. The horizontal displacement
$\eta s$ at a joint retains the starting parameter in the state.

\begin{lemma}\label{lem:strip}
Let $W$ be a Lipschitz section with $W(0,0,0)=0$ and $X_s$ a smooth
nondecreasing family as above with speed less than $b$.
For all small $\eta>0$ the following operations are possible by relaxed
fields fixing zero.
\begin{enumerate}
\item From $(0,s)$ follow $X_s(t)+\eta st/H$ horizontally and
\eqref{eq:height} with this abscissa vertically.
\item From $(\eta s,a)$ follow $X_s(t)+\eta s$ horizontally,
independently of $a$, and \eqref{eq:height} with this abscissa
vertically.
\end{enumerate}
For a nonincreasing family use $-\eta$ instead of $\eta$.
\end{lemma}

\begin{proof}
\noindent\textbf{(1)}\enspace
For the prescribed paths the function $s\mapsto Y_s(t)-s$ has
Lipschitz constant $O(t)$ by \eqref{eq:height} and Gronwall's
inequality. Thus the inverse parameter on the space-time image is
Lipschitz near the start, using $y$ and $t$. Away from the start
the horizontal derivative in $s$ is at least $\eta t/H$.
Hence the prescribed horizontal velocity is Lipschitz on the
compact image. Take a Lipschitz extension and truncate it to $[-2b,2b]$.
The vertical law is $W$ at the actual state and this horizontal
velocity. The track $s=0$ ensures the value zero at the origin.

\noindent\textbf{(2)}\enspace
The horizontal derivative in $s$ is at least $\eta$, so the same
construction uses only $x$ and $t$ for the horizontal velocity.
In particular it prescribes zero horizontal speed on $x=0$.
The argument with reversed order follows by reflection.
\end{proof}

Consequently the height at the end of (1) or (2) differs uniformly
by $o(1)$ as $\eta\to0$ from its value for $X_s$. In (2) one may
start with $x=\eta(s+o(1))$ and a height in error by $o(1)$.
Indeed the equation then uses the perturbed parameter throughout.
We always take the parameter interval slightly larger than needed.
This observation avoids any estimate uniform in $\eta$ on the
Lipschitz constants of the feedbacks.

\subsection{The signs supplied by the first nonzero order}

We describe how to treat one half of the vertical axis when a
coefficient has the appropriate sign. We will use this also at the
end of the proof.

\begin{lemma}\label{lem:half}
Suppose $p\ge1$ and a smooth section as in \eqref{eq:section-jet}
has $c_*\sigma^p>0$ for some $\sigma\in\{-1,1\}$. In any sufficiently
short fixed time $H$, a fixed segment of the negative vertical
axis ending at zero can be taken into an arbitrarily small ball by
relaxed fields. With $c_*\sigma^p<0$ the same holds for the positive
axis. In each case on a small opposite segment the limiting motion
can be taken to be the scalar flow for $x=0$, $\dot x=0$.
\end{lemma}

\begin{proof}
Let $B$ be a nonzero nonnegative smooth function supported in
$(0,H)$. For $X=\sigma rB$ solve \eqref{eq:height} backwards from
zero at $H$. Its initial value is smooth in $r$ and satisfies
\[
    a(r)=-c_*\sigma^p r^p
       \int_0^H e^{-\beta t}B(t)^p\dd t+O(r^{p+1}),
       \qquad \beta=W_y(0,0,0).
\]
Indeed $Y=O(r^p)$ by Gronwall's inequality, after which the expansion
follows by integration of the linear part. Thus $a(r)$ is strictly
monotone for small $r>0$ by Taylor's theorem. The inverse gives
an ordered family, continuous down to $r=0$, extended by the zero
path for the other sign of $a$. We restrict the interval so that
$|\dot X|\le b/2$. Smooth ordered approximation and
Lemma~\ref{lem:strip}(1) prove the claim.
\end{proof}

For $p=0$ the negative-axis conclusion holds directly. At $v=0$ we
can mix $L$ with $P$, using a Lipschitz weight on $P$ equal to one
below $y=-\epsilon$ and zero from $y=0$ onwards. Since $P(0,0,0)>0$
and $L(0,0,0)=0$, a fixed short negative segment reaches $[-\epsilon,0]$ and stays there, for every
sufficiently small $\epsilon>0$.

We can always start with a vertical interval in place of a ball.
For a sufficiently short fixed preparation choose $v$ pointing
toward $x=0$ with magnitude $b$ outside $|x|<\epsilon$, linear inside,
and use $L$ vertically. The horizontal displacement remaining is at
most $\epsilon$ from a fixed sufficiently small ball, and the height
remains in any prescribed small interval by the velocity bound.
This preparation fixes zero. Given a subsequent finite family of
relaxed fields, continuous dependence allows us to take $\epsilon$
as small as needed.

For odd $p$, or for even $p>0$ with $c_-<0<c_+$, both signs in
Lemma~\ref{lem:half} are available. First approximate the contraction
of one half and then of the other. More precisely, choose the second
operation to the desired accuracy first, and use continuous dependence
on its initial states to fix the accuracy of the first operation.
Taking a sufficiently small fixed starting interval accounts for
the scalar flow of the inactive half. The horizontal preparation,
Lemma~\ref{lem:relax} and Proposition~\ref{prop:compress} now give
Theorem~\ref{thm:plane} in these cases.

In all remaining cases we may orient the height so that $p$ is even
and $c_+>0$, $c_-\ge0$. A strictly positive $c_-$ is incompatible with
null reachability, as we shall see. When $c_-=0$, the change of height
needed to move down can be smaller than every power of the horizontal
displacement. The next section obtains motions at all required scales
from the assumed continuous choice.

\section{The cost of a horizontal excursion}\label{sec:cost}

A path that travels out on one side of $x=0$ and returns can lower
the height by waiting at a suitable point. The difficulty is to
control the change of height on the way there and back. We measure
height relative to a graph $y=\phi(x)$. At each point of the graph
we subtract a supporting slope times the horizontal speed from the
lower vertical velocity. The resulting cost per unit time is
minimized at zero horizontal speed. Off the graph the lower bound
includes a bounded divided difference, possibly depending on speed,
times $y-\phi(x)$. We use only a short part of the available time
for travel.

\subsection{A supporting slope}

We are in the even case at the end of Section~\ref{sec:plane}.
Choose a Lipschitz function $\phi$ on a small interval about zero
satisfying
\begin{equation}\label{eq:subgradient}
   \phi(0)=0,\qquad
   \phi'(x)\in\partial_v L(x,\phi(x),0)\quad\text{a.e.}
\end{equation}
Here $\partial_v$ denotes the convex subdifferential in the last
variable. For existence, replace the right hand side by the single
symmetric difference quotient at $\pm\delta$. Solve the resulting
Lipschitz ODE on both sides of zero. The derivatives are uniformly
bounded by Lemma~\ref{lem:sections}. To check \eqref{eq:subgradient}
along a uniformly convergent subsequence, observe that the
supporting inequality for the symmetric slope holds with error
$O(\delta)$ on $|v|\le b$. Indeed the slope lies between the two
one-sided secant slopes at zero. Outside $[-\delta,\delta]$ use
convexity, and inside use the Lipschitz bound. Integrate the
inequality on arbitrary intervals in $x$, pass to the limit and
differentiate, first for rational $v$.

By \eqref{eq:pjet} all the vertical velocities are bounded by
$C(|x|^p+|y|)$. Testing the supporting inequality at $\pm b$
gives the first estimate below, and Gronwall's inequality gives
the second.
\begin{equation}\label{eq:graphsize}
 |\phi'(x)|\le C'(|x|^p+|\phi(x)|),\qquad
 \phi(x)=O(|x|^{p+1}).
\end{equation}
Use a Borel supporting slope $\xi(x)$ everywhere, equal to $\phi'$ a.e.
For instance use $\phi'$ where \eqref{eq:subgradient} holds and a
one-sided derivative of $L$ in $v$ elsewhere. Put
\begin{equation}\label{eq:ell}
 G(x)=-L(x,\phi(x),0),\qquad
 \ell(x,v)=L(x,\phi(x),v)-\xi(x)v\ \ge -G(x).
\end{equation}
Along an absolutely continuous path $x(t)$ the derivative of
$\phi(x(t))$ is $\xi(x(t))\dot x(t)$ a.e. This uses the elementary
one-dimensional change-of-variables fact that $\dot x=0$ a.e. on
the preimage of a null set. To see it directly, on points where
$|\dot x|>1/m$ and
$|x(t+s)-x(t)|\ge |s|/(2m)$ for $|s|\le1/k$ in the domain, the
inverse on each piece of length $<1/k$ is Lipschitz. Take the
countable union over $m,k$.

If $w=y-\phi(x)$ and the horizontal speed has modulus at most $b$,
then
\begin{equation}\label{eq:scalarineq}
    \dot w\ge \ell(x,\dot x)+\alpha(t)w,\qquad
    |\alpha|\le C ,
\end{equation}
where $\alpha$ is the divided difference of $L$ in $y$ (taken
as zero for $w=0$). We have equality for the lower section.
In particular, during a prescribed horizontal motion $X$ from
zero to zero in time $H$, the endpoint height under $L$ is
\begin{equation}\label{eq:action}
 e^{\int_0^H\alpha} a+J_\alpha(X),\qquad
 J_\alpha(X)=\int_0^H
       e^{\int_t^H\alpha}\ell(X(t),\dot X(t))\dd t ,
\end{equation}
where $a$ is the initial height. We use bounds valid for all such
$\alpha$. Throughout the proof $H$ may be arbitrarily small. We
take $e^{CH}\le 1.01$, where $C$ bounds the Lipschitz constant in
\eqref{eq:scalarineq}. Other smallness requirements on $H$ in the
proof of Lemma~\ref{lem:transfer} will likewise be independent of
the motions chosen below.

\subsection{Obtaining all small levels of decrease}

Fix the dimensionless number $\varepsilon=10^{-6}$ and put
$\tau=\varepsilon H/100$. Apply Definition~\ref{def:null} at
time $\tau$ to $(0,a)$, $0\le a\le a_*$. After shrinking $a_*$,
the controls take values in $U$, the states stay in an arbitrarily
small rectangle, and $|\dot x|\le b/4$. The paths depend continuously
on $a$ in the uniform norm by the $L^1$ continuity and the Lipschitz
bound for $f$ on compact sets. Put $M(a)=\max_{0\le t\le\tau}G(x(t))$.
Since $G(0)=0$, $M(0)=0$. From \eqref{eq:scalarineq} and $w(\tau)=0$
we obtain for $a>0$
\begin{equation}\label{eq:budget}
      M(a)>0,\qquad
      \int_0^\tau\ell(x,\dot x)_+\dd t\le 2\tau M(a).
\end{equation}
Indeed, writing $A(t)=\int_0^t\alpha$, we have
\[
    0\ge a+\int_0^\tau e^{-A(t)}\ell(x,\dot x)\dd t
      \ge a+\frac1{1.01}\int_0^\tau\ell(x,\dot x)_+\dd t
                             -1.01\tau M(a)
\]
by \eqref{eq:ell}.
This excludes $c_->0$ by \eqref{eq:graphsize} and
Lemma~\ref{lem:sections}. It also shows exactly where we use a
continuous choice of the original controls. By continuity of $M$
we may prescribe \emph{every} value in $(0,M_*]$ for some $M_*>0$.

For $i\le0$ an integer write
\begin{equation}\label{eq:levels}
  M_i=2^i M_*,\qquad D_i=H M_i,\qquad B_i^*=4\varepsilon D_i.
\end{equation}
To avoid confusion with state balls we shall always use the star
for the height $B_i^*$. Choose a path realizing $M_i$ and a sign
$\sigma_i$ on which it attains $M_i$. Let $r_i$ be the least
$r>0$ with $G(\sigma_i r)=M_i$. Thus
$G(\sigma_i r)\le M_i$ on $[0,r_i]$ and $r_i<r_j$ whenever
$i<j$ and $\sigma_i=\sigma_j$. Reflect the horizontal coordinate
if necessary so that $\sigma_0=+1$. Equivalently, perform
\eqref{eq:subgradient}--\eqref{eq:levels} in the reflected chart
with the reflected graph and the same paths. All smallness conditions
on $M_*$ and on the $r_i$ can be imposed at once by shrinking the
initial interval. No rate of decay of $r_i$ in terms of $M_i$ is
required.

\subsection{Ordered passages between levels}

We build paths of length $H$ going from $x=0$ to $\sigma_i r_i$
and back. They vary monotonically on a given side when the level
increases. At a change to a much higher level on that side there
may be a positive cost proportional to the \emph{higher} level.

\begin{lemma}\label{lem:pulses}
There are horizontal paths $X_i$ of speed at most $b/4$ with
$X_i(0)=X_i(H)=0$, taking values between $0$ and $\sigma_i r_i$,
such that
\begin{equation}\label{eq:gain}
             -2D_i\le J_\alpha(X_i)\le -D_i/2.
\end{equation}
On each side, for $i<j$ there is a continuous interpolation in
$W^{1,1}$ from $X_i$ to $X_j$, ordered by increasing absolute
abscissa at every time, with the same speed and endpoint restrictions,
and satisfying
\begin{equation}\label{eq:passage}
     -2D_j\le J_\alpha(X)\le -D_i/2+\varepsilon D_j.
\end{equation}
From the zero path to $X_j$ this holds with the term $-D_i/2$
omitted. The estimates hold for every $|\alpha|\le C$ in
\eqref{eq:action}.
\end{lemma}

\begin{proof}
We first choose the speeds as functions of position to obtain
order at no extra cost. Then we interpolate by adding an excursion
centered in time.

\noindent\textbf{Step 1. Outward and return speeds.}
For a side $\sigma=\sigma_i$ and direction $\nu=1,-1$, minimize
\begin{equation}\label{eq:velocity}
 \frac{\ell(\sigma r,\nu\sigma v)_++M_i}{v}
           \qquad (0<v\le b/4)
\end{equation}
at each $0\le r\le r_i$. A minimizing speed $v_i^\nu(r)$ is
bounded below by a positive constant for fixed $i$, by comparison
with $v=b/4$. One can choose it measurably, for example by taking
the smallest minimizer. The minimum on each compact speed interval
is measurable by a countable dense set, and comparison of these
minima gives the assertion about the smallest minimizer.
Adding the two minimizing inequalities for $M_i<M_j$ on a common
side gives
\[
        (M_j-M_i)(1/v_j^\nu-1/v_i^\nu)\le0 .
\]
Thus $v_i^\nu\le v_j^\nu$ throughout the common range.

Write $m_i^\nu$ for the minimum in \eqref{eq:velocity}, extended
by zero outside $[0,r_i]$. On the chosen path realizing $M_i$
the coordinate $\sigma x$ crosses this entire segment in each
direction. Thus
\[
 \begin{aligned}
 \sum_{\nu=\pm1}\int_0^{r_i}m_i^\nu(r)\dd r
   &\le \sum_{\nu=\pm1}\int_0^\tau
        m_i^\nu(\sigma x)(\nu\sigma\dot x)_+\dd t\\
   &\le \int_0^\tau\big(\ell(x,\dot x)_++M_i\big)\dd t
     \le 3\tau M_i .
 \end{aligned}
\]
For the first inequality apply the chain rule to the Lipschitz
primitive of $m_i^\nu$, before the first hit of $r_i$ for
$\nu=1$ and after it for $\nu=-1$. In the second inequality
the positive parts use disjoint times, and at each such time
$|\dot x|$ is admissible in \eqref{eq:velocity}. The last
inequality is \eqref{eq:budget}.

We travel at these speeds, using the inverse functions of
$\int_0^r 1/v_i^\nu(\rho)\dd\rho$, with departure at zero and
return at $H$. These primitives and their inverses are Lipschitz
by the two speed bounds, so change of variables is valid on
each leg. The total travel time is at most $3\tau$ and the
integral of $\ell_+$ on the trips is at most $3\tau M_i$.
During the intervening time we stay at $\sigma r_i$, where
$\ell(\sigma r_i,0)=-M_i$. This proves \eqref{eq:gain}, including
the lower bound by $G\le M_i$. The order of the speeds and radii,
with the return timed backwards from $H$, gives $|X_i|\le |X_j|$
pointwise on a common side.

\noindent\textbf{Step 2. Interpolation.}
First grow a shorter excursion of the $j$th path from zero radius
to $r_j$, turning at time $H/2$ without waiting at the turning point.
Use the same position-dependent speeds $v_j^\nu$, waiting at zero
when necessary. Then increase the stay at $r_j$ by moving the
departure earlier and the return later until the excursion is $X_j$.
The absolute value increases pointwise throughout the interpolation
since on each leg the travel time from a fixed position to the
turning point increases with the turning radius. Writing $Y$ for
the new excursion, we use $X=\sigma\max(|Y|,|X_i|)$. This starts
at $X_i$ and ends at $X_j$ by the order proved in Step 1.

This is a continuous interpolation in $W^{1,1}$. For each leg,
the travel derivative of the full-radius path is truncated and
translated continuously in $L^1$. Taking maxima preserves
$W^{1,1}$ continuity, by the formula for the derivative of the
positive part and the vanishing of the derivative a.e. on a level
set. At almost every time the maximum follows one of its two
arguments with its derivative. Outside at most $6\tau$ of travel
time it is at one of the two prescribed radii. Thus
\[
 J_\alpha(X)
 \le 1.01\cdot 3\tau(M_i+M_j)
             -(H-6\tau)M_i/1.01
 \le -D_i/2+\varepsilon D_j .
\]
The lower bound follows from $G\le M_j$ throughout. If the old
path is zero, omit its contribution and the estimate for the
waiting gain. This proves \eqref{eq:passage}.
\end{proof}

The distinction between consecutive levels and consecutive levels
\emph{on one side} is important. When $j=i+1$ the whole transition
in \eqref{eq:passage} lowers the height by an amount of order $D_i$
apart from the scalar multiplier in \eqref{eq:action}. When many
levels are missing on this side, the intervening levels are all
on the opposite side. We next construct a single increasing map of
the vertical axis that uses precisely those levels.

\section{An increasing map of the vertical axis}\label{sec:middle}

Consider successive levels $i<j$ available on the right. During
the passage from $X_i$ to $X_j$, the height may increase by order
$\varepsilon D_j$, much more than the decrease available at $i$.
For each initial height we perform two motions on the right,
separated in time by a transformation of height. As the initial
height increases, first one motion and then the other changes
from $X_i$ to $X_j$. While the first changes, the second is
still at $i$. If the intervening transformation reduces heights
up to $B_j^*=4\varepsilon D_j$ to at most $D_i/20$, the motion at
$i$ will suffice. While the second changes, the first already
gives the decrease at $j$.

This calls for a single increasing map of height that works in
every gap, including gaps of arbitrarily large ratio $D_j/D_i$.
We construct the map for any finite range of levels and let the
range grow as the prescribed terminal radius decreases.

We fix the sections for the upward adjustment and the speed margins
before choosing $H$. With $H$ fixed, we shrink $[0,a_*]$ in
Section~\ref{sec:cost} and $M_*$ in \eqref{eq:levels}, then fix
the starting segment in Section~\ref{sec:assembly}. The truncation,
the collar near zero, the smoothing and the horizontal displacements
may depend on the desired accuracy.

Fix $N<0$ and keep $N\le i\le0$. Adjoin $N-1$ to the list of indices
on the right, with $X_{N-1}=0$ for this convention only. Retain the
values $D_{N-1},B_{N-1}^*$ in \eqref{eq:levels}. The convention for
$X_{N-1}$ does not give a gain at that index.

\begin{lemma}\label{lem:transfer}
For sufficiently small $H$ and then sufficiently small initial
control family in Section~\ref{sec:cost}, the following holds for
every finite truncation. There is a relaxed field on a time interval
of length $2H$ whose terminal map on $x=0$ is
$(0,a)\mapsto(0,K(a))$ on $[-10D_0,2B_0^*]$.
Here $K$ is strictly increasing, $K(0)=0$, and
\begin{align}
  1/2\le K(a)/a\le 2 &\qquad(-10D_0\le a<0), \label{eq:negaxis}\\
  K(B_j^*)\le D_i/20 &\qquad
  \text{for successive indices $i<j$ on the right}.
                                                   \label{eq:checkpoints}
\end{align}
Near this segment its first component is
$\lambda(a)x+o(|x|)$ uniformly, where $\lambda$ is positive and
Lipschitz. The map $K$ has a Lipschitz inverse on its image.
\end{lemma}

The assertion on the first component will be used for points
slightly off the axis. There the factor $\lambda(a)$ can be read
to leading order from the final height, using $K^{-1}$. This will
let us preserve a small displacement that records the original
initial state.

\begin{proof}
The first interval of length $H$ uses the levels on the left to
reduce height. The endpoints can be out of order. In the second
interval we adjust them upwards to a strictly increasing function
of the initial height. A horizontal perturbation keeps the motions
separated at every intermediate time. We give the construction
in five steps.

\noindent\textbf{Step 1. A bound for the lower endpoints.}
For increasing $a>0$ traverse the left-hand levels $k$ in increasing
order. Interpolate from the preceding left-hand path, initially zero,
to $X_k$ as $a$ runs over
\begin{equation}\label{eq:activation}
       [B_{k-1}^*,\,3B_{k-1}^*/2].
\end{equation}
Keep the completed path until the next transition. The intervals
in \eqref{eq:activation} are disjoint. Use the lower section on
$[0,H]$ starting from $(0,a)$ and denote the resulting height by
$l(a)$. For nonpositive $a$ use the zero horizontal path. For
$0<a\le 2B_0^*$ we have
\begin{equation}\label{eq:minorant}
   -2a/\varepsilon\le l(a)\le 2a,\qquad
   \max_{0\le s\le B_j^*} l(s)\le 4B_i^*
            \quad\text{for $i,j$ as in \eqref{eq:checkpoints}.}
\end{equation}
Indeed every activated $k$ has $D_k\le a/(2\varepsilon)$.
Thus \eqref{eq:action} and \eqref{eq:passage} give the first
two bounds. For the maximum, it suffices to consider
$2B_i^*\le a\le B_j^*$ and $j\ge i+2$. The levels
$i+1,\ldots,j-1$ are all on the left. Level $i+1$ has already
been completed. Write $k$ for the last completed level of this
run. If $k<j-1$, then $a\le 3 B_k^*/2$ since level $k+1$
has yet to be completed. If $k=j-1$, then $a\le B_j^*=2B_k^*$,
and the next left level can start no earlier than $B_j^*$.
In either case $a\le 4 B_k^*=16\varepsilon D_k$. By
Lemma~\ref{lem:pulses}, the action on the plateau or during
the passage to $k+1$ is at most $-D_k/3$. Hence $l(a)<0$ there.
These estimates also apply to the first run after $N-1$.

\noindent\textbf{Step 2. Adjusting the endpoints upwards.}
We give the details of this operation because the additional upward
velocity can vanish to high order. The input to the operation is
$l(a)$ at abscissa zero. We use a second interval of length $H$,
retaining the parameter $a$. On this interval the section is a
convex combination
\[
               W_\theta=(1-\theta)W_-+\theta W_+,
                  \qquad 0\le\theta\le1 .
\]
For fixed $a$ the weight is constant in time. We shall arrange,
above a small threshold $\delta>0$, smooth endpoint functions
$E(a,\theta)$ for the two intervals together satisfying
\begin{align}
 E(a,0)&<3a,\qquad E(a,1)>30a,\qquad \partial_\theta E(a,\theta)>0,
                                                  \label{eq:adjust}\\
 \max_{\delta\le a\le B_j^*} E(a,0)&<6 B_i^*
                  \quad\text{for all the pairs in \eqref{eq:checkpoints}}.
                                                  \label{eq:adjbnd}
\end{align}
The threshold can be arbitrarily small compared with $B_{N-1}^*$.
We first verify strict estimates for the unperturbed horizontal
paths, then describe the smoothing and the choice below $\delta$.

\smallskip
\noindent\emph{Case $p>0$.}
Take a fixed nonnegative smooth bump $B$ supported in $(0,1)$
with $\int_0^1 B^p=1$. On the second interval use
\begin{equation}\label{eq:adjustmotion}
       X_a(H+t)=-(Qa/H)^{1/p}B(t/H),\qquad 0\le t\le H .
\end{equation}
Choose smooth sections as in \eqref{eq:section-jet} with coefficients
$\gamma_+>0$ and $\gamma_->0$, the latter as small as desired by
$c_-=0$ and convexity. First fix $\gamma_+$ and $Q$ with
$Q\gamma_+>100/\varepsilon$, then choose $Q\gamma_-<1/100$.
These choices can be made before $H$ and the family of
Section~\ref{sec:cost}. Shrink the rectangle and the speed range
so that the error in the parentheses in \eqref{eq:section-jet}
for either section has modulus at most $1/(100Q)$.
After fixing $H$ we can impose all these restrictions in
\eqref{eq:adjustmotion} by taking $M_*$ small. In particular the
speed can be taken below $b/4$.

With $\gamma_\theta=(1-\theta)\gamma_-+\theta\gamma_+$,
variation of constants for the scalar equation gives
\begin{equation}\label{eq:adjustexpansion}
 \big|E(a,\theta)-l(a)-Q\gamma_\theta a\big|
 \le \tfrac{1}{50}a+C_1H\big(|l(a)|+Qa\big).
\end{equation}
The same bound holds for
$|\partial_\theta E-Q(\gamma_+-\gamma_-)a|$ with $1/50$
replaced by $1/25$ and a possibly larger $C_1$.
Indeed $\int_H^{2H}|X_a|^p=Qa$ and
$\sup|Y|\le C_2(|l(a)|+Qa)$ on the second interval.
The equation for the derivative has inhomogeneous term
$W_+-W_-$ evaluated along the path, with a multiplier between
$e^{-C_2H}$ and $e^{C_2H}$ in its endpoint integral. The difference
between that term and its value at height zero is at most $C_2|Y|$.
All constants depend only on fixed sections and the rectangle.
We take $H$ small enough that the terms multiplied by $H$ in these
bounds are less than $a/100$ by \eqref{eq:minorant}.

For \eqref{eq:adjbnd} we use a slightly more informative estimate.
For $\theta=0$ let $\alpha_-$ be the divided difference of $W_-$
between heights zero and $Y$. We take $e^{C_2H}\le1.01$.
The absolute integral of $W_-(X_a,0,\dot X_a)$ is at most $a/50$
by the choice of $\gamma_-$ and \eqref{eq:section-jet}. Hence
\begin{equation}\label{eq:reserve-adjustment}
       E(a,0)\le e^{\int_H^{2H}\alpha_-}l(a)+a/20,\qquad
                  |\alpha_-|\le C_2.
\end{equation}
For $a\le 2B_i^*$ this suffices. For $2B_i^*\le a\le B_j^*$
in a nonempty run, Step 1 gives
$l(a)\le1.01a-D_k/3$ with $a\le16\varepsilon D_k$, so the expression
in \eqref{eq:reserve-adjustment} is negative. Thus we have the
strict bounds \eqref{eq:adjust}--\eqref{eq:adjbnd}.

\smallskip
\noindent\emph{Case $p=0$.}
Keep $X_a=0$ on the second interval for the moment. Take $W_-=L$
and a smooth section $W_+$ with strictly positive value at the
origin. The lower endpoint is $l(a)$ multiplied by a factor between
$1/1.01$ and $1.01$ since $L(0,0,0)=0$. The upper endpoint exceeds
$30a$ for $a\le2B_0^*$ by shrinking $M_*$. The difference of the
sections is bounded below by a positive constant near zero. After
smooth approximation of $L$ to sufficient accuracy the derivative
in \eqref{eq:adjust} is positive by the scalar variation formula.
The section gap is needed only on a small rectangle, and the fixed
time $H$ is chosen so all the solutions even at weight one remain
there.

\noindent\textbf{Step 3. The junction with the inactive axis.}
We describe smooth data for $a\ge\delta$ satisfying
\eqref{eq:adjust}--\eqref{eq:adjbnd}, together with a choice of
constant weight $\theta_0$ near $\delta$. The value for this weight
will give a strictly increasing endpoint $K_0(a)$ for small labels,
with
\begin{equation}\label{eq:collar}
        3a<K_0(a)<9a\qquad(\delta\le a\le 3\delta/2).
\end{equation}
Take $1000\delta<B_{N-1}^*$. In particular the first horizontal
path is zero for $a\le 4\delta$.

For $p>0$, replace $L$ in the first interval by a smooth approximating
section, using $W_-$ instead on $a\le 2\delta$ with a smooth convex
interpolation in $2\delta<a<3\delta$. At $x=v=0$ all the
sections satisfy $|W(0,y,0)|\le C_3|y|$ by the bound on
$q(0,y,u)$, independently of the approximation. Thus before
the horizontal perturbation, for $0<a\le3\delta$ the new first
endpoint is between $a e^{-C_3H}$ and $a e^{C_3H}$. We require
$e^{C_3H}\le 1.01$. The estimates of Step 2 on
$\delta\le a\le3\delta$ still hold with this endpoint in place
of $l(a)$. In particular $E(a,0)<3a\le9\delta<6B_i^*$.

To extend below $\delta$, multiply
the radius in \eqref{eq:adjustmotion} by a smooth nondecreasing
cutoff $\chi(a/\delta)$ equal to zero up to $1/2$ and one from $1$
onwards, defining the radius as zero also for $a\le0$. Take
$Q\gamma_{\theta_0}=4$. With this weight the endpoint is strictly
increasing on $0\le a\le 2\delta$ for small $\delta$.
For clarity, set $a=\delta z$ there and divide the height by $\delta$.
On the first interval the limiting equation is linear homogeneous.
On the second the limit is
\[
   \dot Y=\beta Y+(4/H)z\chi(z)^p B(t/H)^p ,
   \qquad \beta=(W_{\theta_0})_y(0,0,0),
\]
in the time measured from its start. Here $Y$ denotes the rescaled
height. To see convergence with one derivative in $z$, observe that
at height zero the smooth section factors as $x^p$ times a smooth
function by
\eqref{eq:pjet}, and the height-dependent part factors as $y$ times
a smooth function. The function $z^{1/p}\chi(z)$ extends smoothly
by zero. The limiting derivative of the endpoint is strictly
positive and the limiting endpoint for $1\le z\le 3/2$ is
$(5+O(H))z$. This proves the desired assertions including
\eqref{eq:collar}. On the rest of the inactive axis use these same
two fixed sections with $v=0$.

For $p=0$, approximate $L$ in both intervals by smooth sections
within $o(\delta)$, with $W_-$ denoting the approximation on the
second interval. Write $w_0=W_+(0,0,0)>0$ and use the constant weight
$\theta_0=4\delta/(H w_0)$ near $\delta$. For zero horizontal path
the endpoint on $[\delta/2,2\delta]$ is
$a+4\delta+O(H\delta)+o(\delta)$, since $L(0,y,0)=O(|y|)$.
Its derivative in $a$ is strictly positive as it is a smooth scalar
flow. This proves \eqref{eq:collar} for small $H$ and $\delta$.
All trajectories on this range have height greater than $\delta/3$
at all times. On the smaller inactive part of the axis continue
the same scalar fields but switch smoothly in $y$ to $L(0,y,0)$
below $\delta/3$, completing the switch before $\delta/4$. This
fixes the origin. In both cases the negative axis has the bound
\eqref{eq:negaxis} by the scalar growth estimate.

We now smooth the first horizontal family by the ordered approximation
of Section~\ref{subsec:ordered}, keeping the paths zero for
$a\le 3\delta$. Add to the two joined paths a term
$-\rho\,b_1(t)b_2(a)$, where $b_1$ is smooth, positive on $(0,2H)$
and zero at the ends, and $b_2$ is smooth, zero for $a\le\delta/2$
and has positive derivative above $\delta/2$. The resulting
abscissas have strictly negative $a$ derivative at all interior
times for $a>\delta/2$, including at $H$. The speeds remain within
the fixed margins.

Here is the order of approximation. On every range where we
approximate $L$ by $\widetilde L$, the change of the first
endpoint for a horizontal motion $\widetilde X$ in place of $X$
is bounded by
\[
        C_4\left(H\|\widetilde L-L\|_\infty+
                         \|\widetilde X-X\|_{W^{1,1}}\right).
\]
This follows by comparison with the Lipschitz equation for $L$.
The constant may depend on $H$. For $p=0$ the same comparison
works on the second interval for all weights using
$(1-\theta)L+\theta W_+$. Positivity of the weight derivative
for the smooth equations follows from the strict section gap.
For $p>0$ the second interval already uses fixed smooth sections,
so the endpoint and its weight derivative depend continuously
on the incoming height. On $\delta\le a\le3\delta$ we use the
separate first-endpoint estimate above for $p>0$.

Thus for fixed $\delta$ we may first ensure the strict estimates
\eqref{eq:adjust}--\eqref{eq:adjbnd} by approximating the
sections and smoothing the first motions. With these choices
fixed, varying $\rho$ gives smooth dependence on each compact
active interval, including the region of fixed weight near
$\delta/2$. Taking $\rho>0$ small preserves the estimates,
\eqref{eq:collar} and the positive endpoint derivative at fixed
weight on $[\delta/2,2\delta]$. We now have a smooth function
$E$ on $[\delta,2B_0^*]\times[0,1]$.

\noindent\textbf{Step 4. Choosing the weight.}
We record the monotone interpolation explicitly. On
$[\delta,2B_0^*]$ the nondecreasing function
\begin{equation}\label{eq:majorant}
  \max\left\{\min(10a,20\delta),\
            2\max_{\delta\le s\le a} E(s,0)_+\right\}
\end{equation}
is strictly between the endpoints in \eqref{eq:adjust} and is
at most $12B_i^*$ at each $B_j^*$. It equals $10a$ up to
$2\delta$. Above $3\delta/2$ it may be made smooth with positive
derivative and with arbitrarily small uniform error, keeping this
linear formula near $3\delta/2$. For example extend monotonically,
convolve with a small even mollifier, and add a small smooth
nondecreasing function with positive derivative from $2\delta$
on. We retain the strict estimates and \eqref{eq:checkpoints},
since $12B_i^*=48\varepsilon D_i<D_i/20$.
On $[\delta,3\delta/2]$ interpolate from $K_0$ to $10a$ with a
smooth nondecreasing cutoff constant near both ends.
By \eqref{eq:collar} the derivative stays positive. The resulting
$K$ gives a smooth weight $\theta(a)$ by
$E(a,\theta(a))=K(a)$ and \eqref{eq:adjust}. It joins the fixed
weight on a neighborhood of $\delta$.

\noindent\textbf{Step 5. Realization on a neighborhood.}
Write $(x_a(t),y_a(t))$ for the resulting curves. For each $t$
the map $a\mapsto(x_a(t),y_a(t))$ is injective.
In the open time interval the horizontal derivative is strictly
negative for $a>\delta/2$ and the other points are on the axis in
strict height order. At the two outer times the height derivative
on $a\ge\delta/2$ is positive. At $a=\delta/2$ this derivative
is positive at every time by smooth scalar flow, since both
horizontal cutoffs are flat at the junction and the sections
there are independent of $a$.

Consequently, for some $a_c<\delta/2$ close to $\delta/2$,
\[
           (a,t)\longmapsto (x_a(t),y_a(t),t),
                 \qquad a_c\le a\le 2B_0^* ,
\]
is a smooth embedding on each closed time piece. We extend its
inverse parameter to a neighborhood by local inversion and a
smooth partition of unity. At an endpoint of the parameter
interval one can first extend the smooth data a little, keeping
speeds and weights in the allowed ranges. In this neighborhood
use the prescribed horizontal velocity and weight at the extended
parameter, evaluating all sections at the actual state.

For $a_c<a<\delta/2$ the formulas use zero horizontal speed and
fixed sections and weights. Thus on a smaller overlap they agree
with the extension of the inactive scalar field to nearby states.
For $p=0$ the latter uses the switch of Step 3 with $L(x,y,0)$
in place of $L(0,y,0)$. We may arrange the overlap entirely above
the switch by taking $a_c$ close to $\delta/2$. The switch is
local to the inactive trajectories. Indeed the images in space
and time of disjoint closed parameter intervals are disjoint
compact sets, so away from the overlap the two neighborhoods
can be taken disjoint. Convex cutoffs suffice outside these
neighborhoods. The field is smooth along
the active motions and on a collar, and $x'=0$ on a neighborhood
of the rest of the inactive trajectories.

Let $\mathcal F$ be the flow from time zero to $2H$. Along the
smooth trajectories its Jacobian determinant is positive by the
variational equation on each piece. Since
$\mathcal F(0,a)=(0,K(a))$, we obtain
\[
   D\mathcal F(0,a)=
       \begin{pmatrix}\lambda(a)&0\\ *&K'(a)\end{pmatrix},
       \qquad \lambda(a)=\frac{\det D\mathcal F(0,a)}{K'(a)}>0 .
\]
On the remaining part $\lambda=1$ identically since the horizontal
speed is zero in a neighborhood. Compactness gives
the uniform expansion and the Lipschitz assertion, while the
inverse bound for $K$ follows from $K'>0$ on the smooth compact
part and scalar Lipschitz flow on the rest.
\end{proof}

\section{Composition of the planar motions}\label{sec:assembly}

We finish the case $p$ even, $c_-=0<c_+$. First we use
Lemma~\ref{lem:transfer} between two prescribed motions on the
right. We then implement the composition on a thin neighborhood
of the vertical axis. In this last step we must retain the original
parameter even if many starting heights give the same height after
the first motion.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:plane}]
Choose $H$ so small that $7H<h$ and all the preceding small-time
estimates hold. By the negative-axis construction in
Section~\ref{sec:plane}, in time $H$ some fixed segment of that
axis can be taken arbitrarily close to zero. Use
Section~\ref{sec:cost} with $M_*$ so small that this segment
contains $[-12D_0,0]$ in the height coordinate. We fix
\[
             A=\varepsilon D_0/10.
\]
In particular $A$ is independent of the terminal tolerance.
We divide the rest of the proof into three steps.

\noindent\textbf{Step 1. Two changes of level in succession.}
Take $N\le-4$ and the list of indices on the right in
Lemma~\ref{lem:transfer}, including $N-1$. Define two ordered
horizontal paths $X^1_s,X^3_s$ depending on the initial height
$s\in[-A,A]$. The superscripts denote their positions in the
composition, with $K$ in the second position. Both paths are
zero for $s\le0$. As $s$
increases, for each pair $i<j$ of successive indices on the right
perform two interpolations in the order shown in
Figure~\ref{fig:order}.
\begin{equation}\label{eq:twopassages}
    (X_i,X_i)\ \longrightarrow\ (X_j,X_i)\
                 \longrightarrow\ (X_j,X_j).
\end{equation}
Use Lemma~\ref{lem:pulses} on successive disjoint closed subintervals
of $(0,\varepsilon D_N/2)$, holding the paths fixed between them.
After all passages keep $(X_0,X_0)$, with subscript $0$ denoting
the highest level. Each family is continuous in $W^{1,1}$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth, line cap=round,line join=round]
\begin{scope}
\node at (2.8,3.15) {\textbf{One interpolating path}};
\draw[->] (0,0) -- (6.12,0) node[below] {$t$};
\draw[->] (0,0) -- (0,2.8) node[left] {$|x|$};
\node[left] at (0,1.02) {$r_i$};
\node[left] at (0,2.4) {$r_j$};
\node[below left] at (0,0) {$0$};
\draw[gray!65,dotted] (0,2.4) -- (5.65,2.4);
\draw[gray!65,dotted] (2.825,0) -- (2.825,2.4);
\node[below] at (2.825,0) {$H/2$};
\node[below] at (5.65,0) {$H$};
\draw[gray!90,densely dashed] (0,0) -- (.55,1.02) -- (5.1,1.02) -- (5.65,0);
\draw[rust,thick,dashed] (1.925,0) -- (2.825,2.04) -- (3.725,0);
\draw[blueink,very thick] (0,0) -- (.55,1.02) -- (2.375,1.02)
  -- (2.825,2.04) -- (3.275,1.02) -- (5.1,1.02) -- (5.65,0);
\node[blueink,above] at (1.4,1.02) {$|X_i|$};
\node[rust,anchor=west] at (3.59,1.86) {new peak};
\draw[rust,->] (3.58,1.86) -- (3.01,1.96);
\end{scope}
\begin{scope}[xshift=7.7cm]
\node at (2.85,3.15) {\textbf{Two successive changes}};
\draw[->] (0,0) -- (6.08,0) node[below] {$s$};
\draw[->] (0,0) -- (0,2.8);
\draw[gray!60,dotted] (0,2.38) -- (5.8,2.38);
\node[left] at (0,.58) {$i$};
\node[left] at (0,2.38) {$j$};
\fill[blueink!9] (.65,.04) rectangle (2.2,2.62);
\fill[rust!9] (3.48,.04) rectangle (5.03,2.62);
\draw[blueink,very thick] (0,.58) -- (.65,.58) -- (2.2,2.38) -- (5.8,2.38);
\draw[rust,thick,dashed] (0,.58) -- (3.48,.58) -- (5.03,2.38) -- (5.8,2.38);
\node[blueink,above] at (2.82,2.38) {$X^1_s$};
\node[rust,above] at (2.85,.58) {$X^3_s$};
\node at (1.425,-.31) {$Y\le B_j^*$};
\node at (4.255,-.31) {$Y\le-D_j/3$};
\end{scope}
\end{tikzpicture}
\caption{Interpolation with enlarged travel times (left) and the
successive changes in \eqref{eq:twopassages} as $s$ increases (right), schematically.}
\label{fig:order}
\end{figure}

For the moment evaluate heights alone. From $s$ let $Y(s)$ be the
endpoint under $L$ along $X^1_s$. By \eqref{eq:action} and
Lemma~\ref{lem:pulses},
\[
        -1.01A-2D_0\le Y(s)\le 1.01A+\varepsilon D_0 .
\]
Thus $Y(s)$ is in the interior of the domain of $K$. Use $K(Y(s))$
as initial height for $X^3_s$ under $L$, and write $Z(s)$ for
the result. We claim
\begin{equation}\label{eq:outerbounds}
        -3D_0\le Y(s)\le B_0^*,\qquad
        -10D_0\le Z(s)\le D_N .
\end{equation}
For $s\le0$ these follow from scalar growth and \eqref{eq:negaxis}.
During the first arrow of \eqref{eq:twopassages}, including its
initial plateau, \eqref{eq:action} and \eqref{eq:passage} give
\[
         Y(s)\le1.01s+\varepsilon D_j\le B_j^*,
               \qquad K(Y(s))\le D_i/20.
\]
Hence $Z(s)\le1.01 D_i/20-D_i/2<0$ when $i\ne N-1$.
When $i=N-1$ the last path is zero and $Z(s)\le1.01D_i/20$.
During the second arrow and its plateaus,
$Y(s)\le1.01s-D_j/2\le-D_j/3$, including the final plateau
$j=0$, $s\le A$. Thus
\[
           Z(s)\le -D_j/(6\cdot1.01)+\varepsilon D_j<0 .
\]
Finally $Y(s)\ge-3D_0$ so \eqref{eq:negaxis} and monotonicity give
$K(Y(s))\ge-6D_0$. Hence
$Z(s)\ge-1.01\cdot6D_0-2D_0$. This proves \eqref{eq:outerbounds}.

\noindent\textbf{Step 2. Preserving the parameter.}
For fixed $N$ the map $(0,s)\mapsto(0,Z(s))$ just calculated
can be approximated uniformly by relaxed flows fixing zero.
First extend the two ordered families constantly a little beyond
their extreme labels and smooth them as in
Section~\ref{subsec:ordered}. Denote the resulting heights by
$\widetilde Y,\widetilde Z$. They approximate $Y,Z$ uniformly by
\eqref{eq:height} and continuity of $K$. In particular
$\widetilde Y$ still lies in the interior of the domain in
Lemma~\ref{lem:transfer}. Fix these smooth families before sending
$\eta$ to zero.

By Lemma~\ref{lem:strip}(1) the first motion takes $(0,s)$ to
$(\eta s,\widetilde Y(s)+o(1))$. Lemma~\ref{lem:transfer} and
continuity of $\lambda$ give, after the middle flow,
\begin{equation}\label{eq:transverse}
 x=\eta\big(\lambda(\widetilde Y(s))s+o(1)\big),\qquad
 y=K(\widetilde Y(s))+o(1)
\end{equation}
uniformly. Extend $\Lambda=\log\lambda\circ K^{-1}$ from the
compact image of $K$ to a bounded Lipschitz function of $y$.
During an interval of length $\sqrt{\eta}$ prescribe
\[
     v=\max\{-b,\min\{b,-x\Lambda(y)/\sqrt{\eta}\}\},
                  \qquad \dot y=L(x,y,v).
\]
Since $x=O(\eta)$ initially, the exponential growth bound keeps
$x=O(\eta)$ and the truncation is inactive for small $\eta$.
In this short interval the height changes by $O(\sqrt\eta)$.
Thus, with time measured from the start of the correction,
\[
   \frac{1}{\sqrt\eta}\int_0^{\sqrt\eta}\Lambda(y(t))\dd t
       =\log\lambda(\widetilde Y(s))+o(1)
\]
uniformly. The correction multiplies the abscissa in
\eqref{eq:transverse} by the exponential of the negative of
this average. Consequently
\[
            x=\eta(s+o(1)),\qquad y=K(\widetilde Y(s))+o(1).
\]
Lemma~\ref{lem:strip}(2) for the smoothed third family now gives
$x=O(\eta)$ and $y=\widetilde Z(s)+o(1)$, uniformly in $s$.
The extra time is less than $H$.

\noindent\textbf{Step 3. Choice of accuracies.}
Fix a terminal ball in the original state coordinates. Choose
the final negative-axis operation to send $[-12D_0,0]$ strictly
inside that ball. By compactness and continuous dependence, it
does so on an open neighborhood of the segment. Take $N$ sufficiently
negative in \eqref{eq:outerbounds}, then the errors in Step 2
sufficiently small. The composite flow sends $[-A,A]$ on the
initial axis strictly inside the terminal ball and therefore
does so on a neighborhood of this initial segment.

Finally let $C_0$ bound the vertical speed on the fixed rectangle.
For the preparation of Section~\ref{sec:plane} fix $0<t_0\le H$
with $C_0t_0<A/2$. Starting with $|y|<A/2$, $|x|<bt_0/2$,
we end the preparation with $|y|<A$ and can prescribe the residual
horizontal displacement as small as the preceding neighborhood
requires. Thus the starting ball can be fixed before choosing
any terminal tolerance. All stages together take at most
$t_0+5H+\sqrt\eta<7H<h$ and
stay inside the chosen coordinate neighborhood by our small-time
and size choices. The initial zero-input wait and the approximation
in Lemma~\ref{lem:relax} prove Definition~\ref{def:compress}.
Proposition~\ref{prop:compress} finishes the proof.
\end{proof}

\subsection{A planar example requiring excursions on both sides}
\label{subsec:example}

The two sides in the proof can be essential already for an input
that enters the horizontal equation linearly. We give an example
where the first useful downward velocity is flat and the upward
coefficient can have any positive even order. For an integer
$d\ge1$ consider the two-input system
\begin{equation}\label{eq:example}
         \dot x=u,\qquad \dot y=x^{2d}v^2-G(x).
\end{equation}
Put $r_j=2^{-j}$, $\sigma_j=(-1)^j$, $g_j=e^{-j^2}$ and
$C_j=(g_{j+1}g_{j+2})^{1/2}$ for $j\ge1$. Take nonnegative
smooth bumps $B,D$ of compact support in $(15/16,17/16)$ and
$(5/8,3/4)$ respectively, with $\max B=B(1)=1$ and $\int D=1$.
Set
\[
    G(x)=\sum_{j\ge1}
      \left[g_j B(\sigma_j x/r_j)
                -(C_j/r_j)D(\sigma_j x/r_j)\right].
\]
The supports are disjoint, and the series and each derivative
converge uniformly since $g_j,C_j$ decay faster than every power
of $r_j$. Thus $G$ is smooth and flat at zero. Repeated brackets
of the horizontal input field with the second $v$ derivative
give the vertical direction at zero after $2d$ brackets.
The lower section is $-G$ with supporting slope zero.

Fix a time $T$. A continuous choice from $(0,b)$ for all small
$b>0$ as in Definition~\ref{def:null} cannot keep $x$ on just
one side on each trajectory. If it did, the side would be
constant for small $b>0$ by continuity, since $x\equiv0$ cannot
lower the height. Take $|u|\le1$ by decreasing the interval.
By continuity, $\max|x|$ assumes $(7/8)r_j$ for all large $j$
of the appropriate parity. Such a trajectory crosses the entire
negative bump twice and has $G_+\le g_{j+2}$ throughout.
Consequently
\[
                y(T)-b\ge2C_j-Tg_{j+2}>0
\]
for large $j$, a contradiction.

We check the hypothesis allowing both sides. For large $j$ reserve
a time interval of length $2jr_j+\tau_j$ with $\tau_j=j^{-2}$.
Move from zero to $\sigma_j r_j$ at speed $1/j$, hold for time
$\tau_j$ and return at the same speed. Vary this motion continuously
from rest by increasing the turning radius first, then the holding
time, waiting at zero in unused time. The controls are continuous
in the parameter in $L^1$. On any partial motion
$\int G(x)\dd t\ge-4jC_j$ for large $j$, since
$\sum_{k\ge j} C_k\le2C_j$. The full motion also earns
$\tau_j g_j$ during the hold.

Use disjoint intervals for all $j$ from some sufficiently large
index on, fitting them inside $T/2$. Put $\beta_j=\tau_jg_j/4$.
For $\beta_{j+1}\le b\le\beta_j$ use the full motion $j$, vary
$j-1$ from rest to full and $j+1$ from full to rest as $b$
increases, and keep all other motions at rest. Use linear changes
of the two parameters. Adjacent prescriptions agree at the common
endpoint. For all sufficiently small $b>0$ this gives
\[
        \int G(x)\dd t\ge\tau_j g_j-
             4\sum_{k=j-1}^{j+1}k C_k>b,\qquad
        \int x^{2d}\dd t\ge\tau_j r_j^{2d},
\]
since $C_{j-1}/g_j=e^{-j-1/2}$. Use the nonnegative constant $v$
on this interval of length $T/2$ with
\[
            v^2=\frac{\int G(x)\dd t-b}{\int x^{2d}\dd t}.
\]
Then $y$ ends at zero, and $v\to0$ since the numerator is at most
$Tg_{j-1}$ and $g_{j-1}/(\tau_jr_j^{2d})\to0$. The horizontal
controls also tend uniformly to zero.

For $b<0$ use $x=|b|^{1/(4d)}B_0(t)$ with a fixed nonzero smooth
bump supported inside the same interval and use the same formula
for $v$. Flatness gives $\int G(x)\dd t=o(|b|)$, while
$\int x^{2d}\dd t=|b|^{1/2}\int B_0^{2d}\dd t$. Thus $v\to0$.
At $b=0$ use zero controls. From arbitrary small initial states
first move $x$ linearly to zero in the other half of the time with
$v=0$ and take the resulting height as $b$. This proves
Definition~\ref{def:null}, extending the choice to the whole
plane by radial retraction. Thus Theorem~\ref{thm:plane} applies.

\section{An obstruction to disjoint trajectories in three dimensions}
\label{sec:timing}

The construction for Theorem~\ref{thm:space} will have planar
position $p$, height $z$ and equations
\begin{equation}\label{eq:model}
       \dot p=u,\qquad \dot z=w^2+\mathcal L(p,u)
       \qquad (p,u\in\R^2,\ z,w\in\R).
\end{equation}
We shall specify $\mathcal L$ on a sequence of disjoint disks of
the $p$-plane. To see why disjointness of \emph{trajectories} matters,
consider a feedback as in Definition~\ref{def:stabilize} for some $T$.
Start at phase zero from the states $(0,b)$ with $0\le b\le\rho$.
For small $\rho$ the solutions exist on $[0,T]$, end at zero and have
$|u|\le1$. This follows from \eqref{eq:settle}, continuity of the
feedback and the uniform estimate in the proof of
Proposition~\ref{prop:compress}.
They depend continuously on $b$ in the uniform norm, by forward
uniqueness and compactness. Two distinct members of this family cannot
pass through the same nonzero state at the same time. Indeed, both
must have avoided zero up to that time by \eqref{eq:nodepart}, so
backward uniqueness applies. For a merely continuous feedback
we will use smooth approximations with small terminal errors.

In each disk we prescribe planar excursions, heights along them
and a reward. In Lemma~\ref{lem:select} we consider continuous
families of paths of bounded speed near those whose visits to
the disk are prescribed excursions. The family begins with a
constant exterior path and ends with a path meeting the reward
support. For uniformly small total costs before rewards and
jointly continuous heights sufficiently close to the prescribed
ones during visits, we obtain passages close to many different
excursions. We first show how such passages can require an
equal-time meeting.
In a common coordinate chart with coordinates $(x,y,Z)$, consider
passages along the lines
\begin{equation}\label{eq:lines}
   Q_i(r,x)=(x,\ r+p_i x,\ p_i r+p_i^2x/2).
\end{equation}
Here $p_i$ is a scalar slope, $r$ indexes parallel lines and $x$
increases along a line. We arrange the travel times so that
a continuous traversal of the labels $r$ in each of many groups
necessarily gives a meeting in space and time. We allow arbitrary
continuous shifts of the time origin on each line, repeated labels
and small errors in all three coordinates.

\subsection{Choice of the travel times}\label{subsec:times}

Fix $0<q<1/100$ and a time horizon $\Theta\ge1$. Each motion
will last at most $12q$, while the shifts of its time origin
can range over $[0,\Theta]$. Choose integers
\begin{equation}\label{eq:color-bound}
     J>400\Theta/q,\qquad M>J(1+\lceil100\Theta/q\rceil)^4,\qquad N=M^3 .
\end{equation}
Index the $N$ groups by triples from $\{1,\ldots,M\}^3$ in increasing
lexicographic order. For $i<j$, let $c_{ij}\in\{1,2,3\}$ be the
position of the first differing entry. In any coloring with fewer
than $M$ colors some one color contains pairs of all three types
$c_{ij}$. In fact, if type $k$ is missing within a color, deletion
of entry $k$ is injective on that color. It then has at most $M^2$
members.

Choose $0<p_N<1/100$, which we can further decrease after fixing $N$.
Set
\begin{equation}\label{eq:slopes}
 p_i=4^{i-N}p_N,\qquad a_*=\frac{p_1}{100},\qquad
 l_i=\frac{a_*}{p_i},\qquad x_{ij}=\frac{2a_*}{p_j-p_i}\quad(i<j).
\end{equation}
In \eqref{eq:lines}, lines $i,j$ of labels $r,r'$ meet precisely when
\begin{equation}\label{eq:line-meet}
                 r'=-r,\qquad x=\frac{2r}{p_j-p_i}.
\end{equation}
For $r=a_*$ the meeting positions satisfy
$2l_j<x_{ij}\le 8l_j/3<l_i$. Choose smooth odd nondecreasing
functions $F_j$ bounded by $3$, zero on $[-l_j,l_j]$, such that
\begin{equation}\label{eq:time-levels}
       F_j=c_{ij}\quad\text{on a neighborhood of }x_{ij}
                  \quad(i<j).
\end{equation}
Indeed, for fixed $j$ the $x_{ij}$ increase strictly with $i$.
The triples preceding $j$ and agreeing with it up to any given
entry form a final interval among its predecessors. Hence $c_{ij}$
is nondecreasing in $i$. Smooth monotone interpolation on the
positive axis and odd extension suffice.
For $j=1$ we may take $F_1=0$. Use travel times from $x=0$ given by
\begin{equation}\label{eq:times}
          T_i(x)=q(x+F_i(x)),\qquad T_i'(x)\ge q.
\end{equation}
At $x_{ij}$ the difference $T_j-T_i$ is $q c_{ij}$ and at
$-x_{ij}$ it is $-q c_{ij}$. These differences persist in small
neighborhoods. Their absolute size is independent of the distances
between the points $x_{ij}$.
Figure~\ref{fig:rays} uses the coordinates
$X=x/x_{ij}$ and $Y=(y-(p_i+p_j)x/2)/a_*$.
The lines with labels $\pm a_*$ project to $Y=\pm1-X$ in
group $i$ and to $Y=\pm1+X$ in group $j$. At a common
projected point, equality of heights requires $Y=0$. We use the
plateau values of $T_j-T_i$ only near $X=\pm1$ in the estimates
\eqref{eq:meet-bands}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line cap=round,line join=round]
\begin{scope}[x=1.92cm,y=1.25cm]
\node at (0,1.95) {\textbf{Projection of the four lines}};
\draw[->] (-1.56,0) -- (1.64,0) node[right] {$X$};
\draw[->] (0,-1.59) -- (0,1.62) node[right] {$Y$};
\draw[blueink,very thick] (-.36,1.36) -- (1.4,-.4);
\draw[blueink,very thick] (-1.4,.4) -- (.36,-1.36);
\draw[rust,thick,dashed] (-1.4,-.4) -- (.36,1.36);
\draw[rust,thick,dashed] (-.36,-1.36) -- (1.4,.4);
\foreach \s in {-1,1}{
 \fill[black] (\s,0) circle[radius=2pt];
 \draw[black,fill=white] (0,\s) circle[radius=2.3pt];
}
\node[blueink,left] at (-.36,1.36) {$i,+$};
\node[blueink,right] at (.36,-1.36) {$i,-$};
\node[rust,right] at (.36,1.36) {$j,+$};
\node[rust,left] at (-.36,-1.36) {$j,-$};
\node[below] at (-1,-.27) {$-1$};
\node[below] at (1,-.27) {$1$};
\end{scope}
\begin{scope}[xshift=7.5cm,x=1.85cm,y=1.25cm]
\node at (0,1.95) {\textbf{Difference of travel times}};
\draw[->] (-1.5,0) -- (1.57,0) node[right] {$X$};
\draw[->] (0,-1.59) -- (0,1.62);
\draw[gray!85,densely dotted] (0,1) -- (1,1) -- (1,0);
\draw[gray!85,densely dotted] (0,-1) -- (-1,-1) -- (-1,0);
\draw[sea,very thick] (-1.32,-1) -- (-.85,-1) to[out=0,in=180] (-.45,0)
  -- (.45,0) to[out=0,in=180] (.85,1) -- (1.32,1);
\fill (-1,-1) circle[radius=2pt];
\fill (1,1) circle[radius=2pt];
\node[above left] at (0,1) {$q c_{ij}$};
\node[below right] at (0,-1) {$-q c_{ij}$};
\node[above] at (-1,0) {$-1$};
\node[below] at (1,0) {$1$};
\node[sea,anchor=west] at (.13,1.45) {$T_j-T_i$};
\end{scope}
\end{tikzpicture}
\caption{Equal heights at the filled crossings (left) and the
opposite time differences there (right, schematic interpolation).}
\label{fig:rays}
\end{figure}

\subsection{Robustness under continuous changes of the labels}

We now show that even extremely rapid variation of the time shifts
and reversals in the traversal of the labels cannot avoid a meeting.
Write $I=[-1/2,1/2]$. All intervals of parameters below are compact.

\begin{lemma}\label{lem:timing}
For the data in \eqref{eq:color-bound}--\eqref{eq:times} there
is $\mu>0$ with the following property. For each $i$ let
$r_i,A_i$ be continuous on an interval $U_i$, with
$0\le A_i\le\Theta$ and $r_i$ going from $-3a_*$ to $3a_*$ within
that range. Suppose on $U_i\times I$ we have a continuous state
$Q_i^*(v,x)$ at time $A_i(v)+T_i(x)$ with
\begin{equation}\label{eq:sample}
          |Q_i^*(v,x)-Q_i(r_i(v),x)|<\mu.
\end{equation}
Then for two different groups there are samples with equal states
and equal times.
\end{lemma}

\begin{proof}
We use three steps. First we choose intervals on which to compare
extreme times, then show that one time order holds at spatial
meetings throughout a smaller interval. The final comparison uses
the three values in \eqref{eq:time-levels}.

\noindent\textbf{Step 1. Intervals and colors.}
Choose $0<\delta<a_*/4$ so small that
\[
    (T_j-T_i)\left(\frac{2r}{p_j-p_i}\right)=\pm q c_{ij}
    \quad\text{if }|r\mp a_*|\le 2\delta,\quad i<j .
\]
There are only finitely many conditions. Choose strictly increasing
sequences $b_0,\ldots,b_J$ from $2a_*$ to $3a_*$ and
$e_0,\ldots,e_J$ from $\delta/2$ to $\delta$.
For each group choose nested intervals
$U_{i,0}\subset\cdots\subset U_{i,J}=U_i$ on which $r_i$ goes
from $-b_k$ to $b_k$ within $[-b_k,b_k]$ at level $k$.
Proceed downwards in $k$ by taking the last hit of $-b_k$ before
the first hit of $b_k$ in the preceding interval.

Let $M_{i,k}^\pm,m_{i,k}^\pm$ be the maximum and minimum of $A_i$
on
\[
           \{v\in U_{i,k}: |r_i(v)\mp a_*|\le e_k\}.
\]
The four extrema are monotone in $k$ since these compact nonempty
sets are nested. Their combined variation is at most $4\Theta$. Thus some
$k<J$ has all four changes from $k$ to $k+1$ less than $q/100$.
Color group $i$ by this $k$ and the four integers
$\lfloor100t/q\rfloor$ for its four extrema $t$ at $k$.
By \eqref{eq:color-bound} a single color contains pairs with all
three values of $c_{ij}$. Denote by $M^\pm,m^\pm$ the four left
endpoints of its bins. Within this color the corresponding extrema
at $k$ and $k+1$ differ from these endpoints by at most $2q/100$.

\noindent\textbf{Step 2. Time order at spatial meetings.}
Fix such a pair $i<j$. For $v\in U_{i,k}$ compare samples in the
box $(x,x',v')\in I\times I\times U_{j,k+1}$. Put
$X=2r_i(v)/(p_j-p_i)$. The exact difference
$Q_i(r_i(v),x)-Q_j(r_j(v'),x')$ is the image of
\[
          (x-X,\ x'-X,\ r_j(v')+r_i(v))
\]
under the matrix
\[
       \begin{pmatrix}
            1&-1&0\\
            p_i&-p_j&-1\\
            p_i^2/2&-p_j^2/2&-p_j
       \end{pmatrix},
\]
of determinant $(p_j-p_i)^2/2$. Apply its inverse to the difference
of the perturbed states and call the result $D$. Each component
of $D$ has strictly opposite signs on the corresponding box faces
for sufficiently small $\mu$. Indeed $|X|\le3x_{ij}<1/2$ and
$b_{k+1}>b_k$. At a zero of $D$, by further decreasing $\mu$,
\begin{equation}\label{eq:meet-bands}
 \begin{split}
   |r_i(v)\mp a_*|\le e_k\quad\Longrightarrow\quad&
     |r_j(v')\pm a_*|\le e_{k+1},\\
   & |T_j(x')-T_i(x)\mp q c_{ij}|<q/100 .
 \end{split}
\end{equation}
This follows from the gaps $e_{k+1}-e_k$, continuity of the
travel times and the choice of $\delta$. The choices of $\mu$
are uniform over all the given continuous functions, since the
matrices, gaps and travel times form a fixed finite list.

We use the elementary box form of the intermediate value theorem.
A continuous vector function on a box with opposite strict signs
on corresponding faces has a zero. Indeed after changing component
signs so the field points inward, apply Brouwer's fixed point theorem
to the projection of the identity plus the field onto the box.
Hence for each $v$ we have at least one spatial meeting. Assume
none occurs at equal times. Then one of the two strict time orders
is attained for \emph{every} $v\in U_{i,k}$, possibly at different
zeros of $D$. Otherwise at two values of $v$ all spatial meetings
would have opposite orders. On the box extended by the intervening
$v$ interval, append to $D$ the time difference
\[
          A_i(v)+T_i(x)-A_j(v')-T_j(x')
\]
plus a term $C(v)|D|^2$. At the two end faces choose $C$ of the
corresponding sign and sufficiently large magnitude that the
fourth component has this sign on the whole face. This is possible
by compactness and the strict sign on the zero set there.
Interpolate $C$ linearly. The box theorem in four variables gives
an equal-time meeting, a contradiction.

\noindent\textbf{Step 3. Incompatible differences of extrema.}
If group $i$ can always be taken earlier, apply
\eqref{eq:meet-bands} at a maximizer for each of the two signs.
Then
\[
          M_{i,k}^\pm\le M_{j,k+1}^\mp\ \pm q c_{ij}+q/100,
       \qquad |M^+-M^--q c_{ij}|<q/5 .
\]
If group $j$ can always be taken earlier, apply
\eqref{eq:meet-bands} at the two minimizers. We get
\[
          m_{i,k}^\pm\ge m_{j,k+1}^\mp\ \pm q c_{ij}-q/100,
       \qquad |m^+-m^--q c_{ij}|<q/5 .
\]
In each case one sign bounds the difference from above and the
other from below. Replacing the two extrema by their bin endpoints
costs at most $4q/100$ in total. The two differences for the
common color cannot approximate all three of $q,2q,3q$ within
$q/5$. This proves the lemma.
\end{proof}

\section{A smooth cost on a disk}\label{sec:disk}

We realize the passages of Section~\ref{sec:timing} by controlling
the rate of change of height in \eqref{eq:model}. In one disk we
first prescribe paths with zero total cost. They run out along
one spiral, cross to a second spiral and return along it.
The index of the turn determines the passage in \eqref{eq:lines}.
Where distinct passages cover the same point, each has its own
formula for the accumulated height. We compare the derivatives
of these formulas on the prescribed velocities to estimate the
cost of paths near the prescribed excursions.

\subsection{The two spirals and the intervening segments}

Use the open disk $\mathcal B$ of radius 15 centered at the origin
of a local plane, with annular coordinates
\[
       \Phi(x,\theta)=(10-x)(\cos\theta,\sin\theta),\qquad |x|<6 .
\]
The initial point on the boundary is $o=(15,0)$. First fix $q,\Theta$
and the integers in \eqref{eq:color-bound}. We will take $p_N$ small
enough for the geometric inequalities below, and only then fix the
travel times and $\mu$ of Lemma~\ref{lem:timing}.
Write $S=2\pi N$, $s_i=(2i-1)\pi$. Let
\begin{equation}\label{eq:strip}
 \begin{split}
   D&=\{(s,x):0\le s\le S,\ a(s)\le x\le b(s)\},\\
   a(s)&=c(s)-h(s),\qquad b(s)=c(s)+h(s),\\
   P(s,x)&=\Phi(x,s+g(s)x).
 \end{split}
\end{equation}
Here $c$ and $h$ are smooth. For precise choices take
\[
          c(s)=-1/2+s/S-(9/2)\chi(s)
\]
where $\chi$ is nonincreasing, one near zero and zero from $1$
onwards. Take $h=2$ on $|s-s_i|\le1/2$ and $h=1/(10N)$ outside
$|s-s_i|<1$ for all $i$, using the same smooth nonincreasing
function of $|s-s_i|$ on every transition. Near zero modify
the value $1/(10N)$ by a smooth factor
increasing from zero to one by $s=1$, positive for $s>0$ and
at most $2s$ for $0\le s\le1$. We require $a(s)>-5$ for $s>0$.
For example the factor may be taken at most $3s/2$ near zero
and throughout $[0,1]$, since $3/(20N)<1/S$.
Thus $D$ meets $x=-5$ only at its tip $\lambda_0=(0,-5)$,
$P(\lambda_0)=o$, and $P(D)\setminus\{o\}\subset\mathcal B$.

On $|s-s_i|\le 3/2$ put
\begin{equation}\label{eq:potential}
      g(s)=p_i,\qquad H(s,x)=p_i(s-s_i)+p_i^2 x/2 .
\end{equation}
Multiply each of these formulas by a smooth cutoff equal to one
on this range and zero for $|s-s_i|\ge 2$, summing over $i$.
They define smooth functions on a neighborhood of the strip,
both zero near $s=0$. We call each local inverse of $P$ a lift
to the strip, and say that distinct lifts of the same point lie
on different sheets.

For sufficiently small $p_N$, the map $P$ is a local diffeomorphism
on a neighborhood of $D$, since $1+g'(s)x>0$. All multiple
covering takes place where \eqref{eq:potential} holds. In fact if
two points give the same image, they have the same $x$ and their
$s$ coordinates differ by $2\pi k+O(p_N)$. For distinct points
we may suppose $k\ge1$, by strict monotonicity of $s+g(s)x$.
At the larger parameter the center $c$ is larger by at least
$1/N-O(p_N/S)$. If both widths $h$ are at most $1/(10N)$, the
two intervals of $x$ are disjoint. Otherwise both parameters are
within $1+O(p_N)$ of their respective $s_i,s_j$, with $j>i$.
In these ranges $h$ repeats with period $2\pi$, so the widths
differ by $O(p_N)$ by smoothness. Taking $p_N$ small compared
with $1/N$, \emph{both} endpoints $a,b$ are strictly larger at
the larger parameter whenever the images coincide.

For $0<s\le S$ define an excursion of label $s$ from $o$ to $o$
as the projection by $P$ of three successive motions in $D$.
The first follows the lower boundary $(s',a(s'))$ from $0$ to $s$
at parameter speed $S/q$. The second, called the ray of label $s$,
increases $x$ from $a(s)$ to $b(s)$ at that label. The third
follows the upper boundary $(s',b(s'))$ back to zero at speed
$-S/q$. The ray has time density $\omega(s,x)=\dd t/\dd x>0$.
Use $\omega=T_i'(x)$ on $|s-s_i|\le1/2$, and $\omega=q$ outside
all the intervals $|s-s_i|<1$. Interpolate smoothly by a convex
combination depending only on $s$. Thus
\begin{equation}\label{eq:duration}
 \mathcal T(s)=2qs/S+\int_{a(s)}^{b(s)}\omega(s,x)\dd x
               \le 12q .
\end{equation}
Here $b-a\le4$ and the total variation of each $F_i$ is at
most 6. The duration tends to zero at $s=0$, where we take the
empty excursion. The planar velocities, extended by zero to a
common time interval, are uniformly bounded and depend continuously
on the label in $L^1$. This follows by smooth dependence on each
of the three pieces and continuity of the joining times.

Along the ray with $s=s_i+r$, $|r|\le 3a_*$, the range of $x$
contains $I$. In the chart $y=\theta-\pi$ modulo $2\pi$, close
to zero, the triple $(x,y,H)$ there is exactly $Q_i(r,x)$.
Its time from $x=0$ to $x$ is $T_i(x)$. The construction will
preserve these statements to within the tolerance of
Lemma~\ref{lem:timing} for all paths relevant to the obstruction.
Figure~\ref{fig:strip} shows the passage from the strip to the
plane for two turns. Near angle zero, the closed turns $i$ and
$i+1$ share the edge $s=2\pi i$ and each point of the image
has just one lift. Distinct lifts occur where the strip widens near
angle $\pi$. The proof uses the much larger number of turns in
\eqref{eq:color-bound}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line cap=round,line join=round,
       flow/.style={postaction={decorate},
       decoration={markings,mark=at position #1 with {\arrow{Stealth[length=5pt,width=5pt]}}}}]
\input{figures/strip-data}
\begin{scope}[x=1.88cm,y=.57cm]
\node at (2,4.2) {\textbf{Excursion in the strip}};
\draw[gray!75,->] (-.12,0) -- (4.27,0) node[right,black] {$s$};
\draw[gray!75,->] (0,-5.18) -- (0,3.01) node[left,black] {$x$};
\filldraw[draw=gray!80,fill=blueink!11] plot coordinates {\LeftFirst} -- cycle;
\filldraw[draw=gray!80,fill=rust!12] plot coordinates {\LeftSecond} -- cycle;
\draw[blueink,thick,flow=.30,flow=.58,flow=.87] plot coordinates {\Outgoing};
\draw[rust,thick,dash pattern=on 3pt off 1pt,flow=.18,flow=.49,flow=.76] plot coordinates {\Returning};
\draw[sea,very thick,flow=.56] \LeftA -- \LeftB;
\draw[gray!90,densely dashed] (2,.65) -- (2,-3.35);
\fill (0,-5) circle[radius=1.7pt] node[right] {$\lambda_0$};
\node[blueink,below] at (1,-2.25) {$a(s)$};
\node[rust,above] at (1,1.75) {$b(s)$};
\node[below] at (2,-3.35) {$2\pi$};
\node[below] at (3,-1.82) {$s_2$};
\node[above] at (3,2.25) {ray};
\node[below] at (4,-.16) {$S$};
\node at (1,0) {$s_1$};
\end{scope}
\begin{scope}[shift={(11.53,-.60)},x=.185cm,y=.185cm]
\node at (0,16.2) {\textbf{Planar image}};
\draw[gray!80] (0,0) circle[radius=2.775cm];
\filldraw[draw=blueink,line width=.45pt,fill=blueink!20] plot coordinates {\RightFirst} -- cycle;
\filldraw[draw=rust,line width=.52pt,dash pattern=on 2pt off 1pt,fill=rust!25,fill opacity=.66]
    plot coordinates {\RightSecond} -- cycle;
\draw[sea,very thick,flow=.72] plot coordinates {\RightRay};
\fill (15,0) circle[radius=1.7pt] node[above right] {$o$};
\fill (0,0) circle[radius=1pt];
\node at (1.1,4.4) {overlap};
\draw[->] (-2.4,4.3) -- (-9.35,2.6);
\end{scope}
\end{tikzpicture}
\caption{An excursion and the projected turns of \eqref{eq:strip},
sampled with $N=2$ and $p_2=10^{-3}$ for illustration.}
\label{fig:strip}
\end{figure}

\subsection{The derivative inequality on different sheets}

For $\lambda=(s,x)\in D$ write
\[
                 h_\lambda=\dd H_\lambda(\dd P_\lambda)^{-1}.
\]
This is a covector in the local plane at $P(\lambda)$. At each
$\lambda$ prescribe the projected ray velocity
$\dd P_\lambda(0,1/\omega(s,x))$, and at the boundaries also
the respective projected boundary velocities
\[
      \frac Sq\dd P_\lambda(1,a'(s)),\qquad
      -\frac Sq\dd P_\lambda(1,b'(s)).
\]
Use both boundary prescriptions at the tip. Let $G$ be the
compact set of pairs $(P(\lambda),v)$ thus prescribed. The cost
assigned to such a pair is $h_\lambda v$. To see why this can
be extended to a smooth cost that bounds each derivative from
above, suppose $P(\lambda)=P(\lambda')$, $\lambda\ne\lambda'$.
For any velocity $v$ prescribed at $\lambda$,
\begin{equation}\label{eq:strictlift}
                        (h_\lambda-h_{\lambda'})v>0 .
\end{equation}
Indeed in $(x,\theta)$ coordinates the two covectors are
$(-p_i^2/2,p_i)$ and $(-p_j^2/2,p_j)$, for the indices of
$\lambda$ and $\lambda'$, respectively. On the ray the difference
evaluated at its velocity is $(p_i-p_j)^2/(2\omega)>0$.
At the lower boundary we have $j<i$ by the order of the endpoints
in \eqref{eq:strip} proved after \eqref{eq:potential}.
Indeed $j>i$ would place $x=a(s)$ strictly below
the interval for the other lift. The velocity in $(x,\theta)$
coordinates is $(S/q)(a',1+p_i a')$, so the difference is
\[
        (S/q)(p_i-p_j)\big(1+(p_i-p_j)a'(s)/2\big)>0 .
\]
At the upper boundary $j>i$ and the formula uses $-S/q$ and
$b'$ instead. We have taken $p_N$ small enough for both
parentheses to be positive. In particular a pair in $G$ has
only one prescribing lift.

We need the same comparison for paths just outside the prescribed
strip. The following extension keeps track also of points near the
disk boundary, where paths in the exterior may move freely.

\begin{lemma}\label{lem:cost}
There are a compact neighborhood $D^+$ of $D$ in the local
diffeomorphism domain and a function $L\in C^\infty(\R^2\times\R^2)$
vanishing for $p\notin\mathcal B$ with the following properties.
\begin{enumerate}
\item For $\lambda\in D^+$, $p=P(\lambda)\in\mathcal B$,
\begin{equation}\label{eq:calibrate}
               L(p,v)\ge h_\lambda v \qquad(v\in\R^2).
\end{equation}
Equality holds exactly for $\lambda\in D$ and $v$ prescribed at
$\lambda$.
\item On an open neighborhood of
\[
       (\R^2\setminus\mathcal B)\ \cup\
       P(D\cap\{s\le1/4\})
\]
the function $L$ is nonnegative. At points of this neighborhood
inside $\mathcal B$ its zeros are precisely the prescribed pairs
there, on unique sheets with $s<1/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\noindent\textbf{(1)}\enspace
Distinct lifts in a fixed sufficiently small compact enlargement
are separated by a positive distance in the parameter plane, by
local injectivity and compactness. Thus \eqref{eq:strictlift}
continues to hold when the competing lift $\lambda'$ ranges over
a sufficiently small $D^+$. Otherwise a limiting competing lift
in $D$ would contradict \eqref{eq:strictlift}.

Near each pair of $G$ choose the local inverse $\lambda(p)$
through its prescribing lift and use the smooth function
$h_{\lambda(p)}v$. Shrink the neighborhood of the pair so that
this function strictly exceeds $h_{\lambda'}v$ for all competing
lifts in $D^+$, and the inverse gives the prescribing lift for
all pairs of $G$ in the neighborhood. Both assertions follow
by compactness, the separation and \eqref{eq:strictlift}.
Use a finite set of these neighborhoods and its complementary
open set $(\R^2\times\R^2)\setminus G$ for a smooth partition
of unity. On that last set use $C(1+|v|^2)$ with $C$ so large
that it strictly exceeds every $h_\lambda v$ on $D^+$.
The weighted sum majorizes every derivative at a lift and agrees
with the cost on $G$.

To ensure strictness off $G$ add a smooth nonnegative function
with zero set exactly $G$. One construction sums nonnegative
bumps in a countable cover of the complement by balls with
closures in the complement, positive on smaller balls still
covering it. Multiply the $j$th bump by a positive constant
making its $C^j$ norm at most $2^{-j}$. At a pair of $G$ the
strict inequality for any other lift is already guaranteed by
\eqref{eq:strictlift}.

\noindent\textbf{(2)}\enspace
The indicated closed set is disjoint from $P(D\cap\{s\ge1/2\})$.
Choose $D^+$ small, and shrink the inverse neighborhoods in
the construction so that near this closed set all inverse terms
used have $H=0$ identically and all lifts in $D^+$ have $s<1/2$.
Here the widths in \eqref{eq:strip} separate the first part of
the strip from the later turns. Only the positive default and
nonnegative terms remain in this region. Multiply the resulting
function by a smooth spatial cutoff, strictly positive in
$\mathcal B$, zero outside it and one except in a small collar
of the boundary in this region. This preserves \eqref{eq:calibrate}
and the asserted equality cases since the covectors vanish in
the collar.
\end{proof}

By integration of \eqref{eq:calibrate}, each prescribed excursion
has total cost zero, and the cost up to any point on it is $H$
of the lifted point. Choose also a smooth function $R\ge0$,
supported in a small closed ball inside $\mathcal B$ in the
image of the interior of the strip where $S-1/2<s<S-1/4$.
We choose the ball so that all its lifts in $D$ lie in this
range and $R$ is positive at one interior point. This is possible
by the separation outside the overlaps. An excursion through
this point has strictly negative integral of $L-R$. Every
excursion has nonpositive integral of $L-R$.

The sign of the net cost matters for the null controls. For
the continuous families in Lemma~\ref{lem:select}, the last
path need only touch $\operatorname{supp}R$, even if $R$ vanishes
along the entire path. We next specify the neighborhood, speed
bound and small tolerances on the full integrals of $L$ and the
height errors for families beginning with a constant exterior path.

\section{Paths of small cost near the prescribed excursions}
\label{sec:rigidity}

The cost $L$ may take negative values. In this section we obtain
a nonnegative integral on a neighborhood of a compact set of
paths of bounded speed, together with control of all partial
integrals. Consider a continuous family in this neighborhood
from the constant exterior path to a path meeting
$\operatorname{supp}R$. If the full integrals of $L$ are uniformly
small and the jointly continuous heights satisfy
\eqref{eq:close-height} during visits, we obtain the samples
of Lemma~\ref{lem:timing} in the proof of Lemma~\ref{lem:select}.

Fix a point $e$ outside $\overline{\mathcal B}$ and a finite speed
bound $V>0$. Write $\mathcal P$ for the compact metric space, in
the uniform norm, of $V$-Lipschitz paths $\gamma:[0,\Theta]\to\R^2$
with $\gamma(0)=e$ and $\gamma(\Theta)\notin\mathcal B$.
A \emph{visit} is a connected component of
$\{t:\gamma(t)\in\mathcal B\}$. Let $E\subset\mathcal P$ consist
of paths for which each visit is one of the prescribed excursions
of Section~\ref{sec:disk}, with its specified speeds. There is
no constraint beyond the given speed bound on motions outside
$\mathcal B$. In particular the constant path at $e$ belongs
to $E$. We allow infinitely many visits.

\subsection{Lifts and compactness}

The lift of a path in $E$ is the prescribed motion $(s(t),x(t))$
in $D$ during each visit and the tip $\lambda_0$ at all other
times. It is unique by local injectivity, since each visit starts
at $o$ with its unique lift. The lifts have a common Lipschitz
bound. Indeed the derivative during visits is bounded in norm by
$V\sup_D\|(\dd P)^{-1}\|$. Since both ends of every visit have
the same lift, this gives the bound also across different visits
and their accumulation points.

We will need to identify limits in which velocities might oscillate.
Here is the elementary observation that we use. Suppose uniformly
$V$-Lipschitz paths $\gamma_j$ converge uniformly to $\gamma$ on a
closed interval and, for a continuous nonnegative function $\psi$,
\begin{equation}\label{eq:excess}
                  \int\psi(\gamma_j,\dot\gamma_j)\dd t\to0 .
\end{equation}
At every interior time $t$ the compact set
$Z_t=\{v:|v|\le V,\ \psi(\gamma(t),v)=0\}$ is nonempty and, at
points of differentiability, $\dot\gamma(t)\in\co Z_t$.
In fact at velocities of distance at least $\epsilon$ from $Z_t$
the integrand has a positive lower bound near $t$ for large $j$,
by compactness. This also excludes an empty $Z_t$. On a fixed
sufficiently short interval starting at $t$ the fraction of such
velocities tends to zero. Indeed if this fraction on $[t,t+h]$
is $\theta_j$, then
\[
 \operatorname{dist}\left(
       \frac{\gamma_j(t+h)-\gamma_j(t)}{h},\co Z_t\right)
       \le\epsilon+2V\theta_j .
\]
First let $j\to\infty$, then $h\downarrow0$ and finally
$\epsilon\downarrow0$. The same reasoning applies to a closed
graph of allowed velocities when the approximating pairs lie
on the graph. One may take distance to the graph as $\psi$.

Suppose a visit has a continuous lift in $D$, with planar velocity
a.e. in the convex hull of the velocities prescribed at this lift.
The lift tends to $\lambda_0$ at both ends, by compactness and the
unique contact with the disk boundary. Local inversion gives a
locally Lipschitz lift. We show that it is a single excursion. In
$a(s)<x<b(s)$ only the ray is allowed. At $x=a(s)$ differentiate
$x-a(s)=0$ a.e. on that set. The ray has strictly positive
derivative of $x-a(s)$, whereas the lower boundary velocity has
derivative zero. Thus only the latter is used a.e. on this
boundary. The same argument applies at $x=b(s)$. In the open
visit $s>0$, and
\[
                       \frac{x-a(s)}{b(s)-a(s)}
\]
is locally absolutely continuous and nondecreasing. Where the
ratio is strictly between zero and one, $s$ is constant and
the ratio has derivative $1/(\omega(s,x)(b(s)-a(s)))>0$ a.e.
This part is a single interval by monotonicity. It cannot reach
either end of the visit, where $s$ tends to zero. Staying on a
single boundary throughout would also be impossible, since
there the parameter speed is constant and nonzero. Thus a lift
starting and ending at the tip follows the lower boundary, one
ray and the upper boundary, in that order.

It follows that $E$ is compact and that its lifts vary continuously
in the uniform norm. Indeed, in a converging sequence of paths in
$E$, take any uniformly convergent subsequence of the lifts. The
limit lift must be the tip outside visits, since the only point of
$P(D)$ on the disk boundary is $o$. On each compact subinterval
of a visit the projections and lifts converge, and the closed-graph
observation applies to the prescribed strip velocities at the
lifts. The preceding characterization proves that the limit
belongs to $E$, with its unique lift. This also proves the claimed
continuity.

\subsection{The cost of nearby paths}

We now extend the height along a lift to nearby paths. We also
retain the label $s$ away from the tip. Fix a smooth function
$\xi$ zero for $s\le 1/8$, equal to $s$ for $s\ge1/4$, and
satisfying $0\le\xi(s)\le s$ for $s\ge0$.

\begin{lemma}\label{lem:rigid}
There is $r>0$ such that on the closed $r$-neighborhood
$\mathcal U$ of $E$ in $\mathcal P$ there are continuous maps
$\gamma\mapsto H_\gamma,\sigma_\gamma$ to $C([0,\Theta])$ with the
following properties.
\begin{enumerate}
\item On $E$ their values are $H$ and $\xi(s)$ evaluated on the
lift. For every $\gamma\in\mathcal U$ both are zero outside visits.
The function
\begin{equation}\label{eq:prefix}
             t\longmapsto \int_0^t L(\gamma,\dot\gamma)\dd t'
                                     -H_\gamma(t)
\end{equation}
is nondecreasing.
\item Within $\mathcal U$, $\int_0^\Theta L(\gamma,\dot\gamma)\dd t\to0$
implies $\operatorname{dist}(\gamma,E)\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\noindent\textbf{(1)}\enspace
Take a reference path in $E$ uniformly close to $\gamma$ and
write $\lambda(t)$ for its lift. Where its parameter $s(t)$
exceeds $1/16$, invert $P$ near $\lambda(t)$ at the actual
point $\gamma(t)$, using $D^+$ from Lemma~\ref{lem:cost}.
These inverses exist uniformly for sufficiently close paths,
by local inversion on the compact set $D\cap\{s\ge1/16\}$.
The image of this compact set is inside the disk. The resulting
points in $D^+$ vary continuously on this part of the interval,
since the local inverses match on overlaps close to the same
lift. Use $H$ and $\xi$ of the resulting coordinates there.
Where $s(t)\le1/16$, put both values zero. These prescriptions
agree in a collar of the threshold, since $H$ and $\xi$ vanish
there. In the latter region the actual point may be outside the
image of the strip. It is in the neighborhood of
Lemma~\ref{lem:cost}(2), even when the reference path is moving
outside the disk.

For clarity, the choices can be made independent of the reference
path. Local inverses near $D$ can be chosen with a common positive
image radius and with the inverse value as close as desired to the
given lift, by compactness. In a fixed enlargement distinct lifts
of a given point have a positive minimum separation. Two reference
paths within $2r$ of $\gamma$ have lifts uniformly close for small
$r$ by uniform continuity on $E$. Hence the two inverse values
must coincide where both are used, and at a switch to zero the
other prescription is already zero. Taking these margins to hold
for reference errors up to $2r$ proves the continuity of both
maps on $\mathcal U$, using a common reference locally.

Along each $\gamma$ the function $H_\gamma$ is locally Lipschitz
in time, given locally by a smooth function of the position or by
zero. The derivative inequality \eqref{eq:calibrate} and the
nonnegativity assertion in Lemma~\ref{lem:cost}(2) show that
\eqref{eq:prefix} is nondecreasing.

\noindent\textbf{(2)}\enspace
Take a sequence with total costs tending to zero and pass to
a uniformly convergent subsequence with limit $\gamma\in\mathcal U$.
Fix a reference path for the limit, also valid for the tail of
the subsequence. On each small closed interval inside a visit of
$\gamma$, write $H_{\gamma_j}(t)=\mathcal H(\gamma_j(t))$
in one inverse chart or with $\mathcal H=0$. These local choices
are valid up to a further subdivision. By (1) the integral on
this interval of
\[
             \psi(p,v)=L(p,v)-\dd\mathcal H_p v
\]
along the approximating paths tends to zero. We apply the
observation following \eqref{eq:excess}. In an inverse chart,
Lemma~\ref{lem:cost}(1)
implies that the inverse point belongs to $D$, and the limiting
velocity a.e. belongs to the convex hull of the prescriptions
there. Applying $(\dd P)^{-1}$ at that lift gives the corresponding
inclusion in strip coordinates. In a zero chart,
Lemma~\ref{lem:cost}(2) gives a unique
lift near the tip with the same velocity conclusion. These
lifts agree where the charts join, by the choice of the collar
and uniqueness there. The visit extends to its endpoints with
lift $\lambda_0$, since its projection lies in $P(D)$ and can
meet the boundary only at $o$. Thus every visit is a prescribed
excursion. Every subsequential limit belongs to $E$, as required.
\end{proof}

\subsection{Following one excursion through a continuous family}

The next consequence of Lemma~\ref{lem:rigid} is where we need
continuity with respect to the initial state. Several visits can
occur on a single path. Selecting the one with largest label need
not be continuous.

\begin{lemma}\label{lem:select}
With $\mathcal U$ as in Lemma~\ref{lem:rigid}, there is $\eta>0$
with the following property. Suppose $\gamma_\beta$ is a
continuous path in $\mathcal U$, $0\le\beta\le\beta_*$, starting
at the constant path at $e$, with
\[
   \int_0^\Theta L(\gamma_\beta,\dot\gamma_\beta)\dd t\le\eta
                         \qquad(0\le\beta\le\beta_*),
\]
and $\gamma_{\beta_*}$ meets $\operatorname{supp}R$.
Let $Z_\beta(t)$ be continuous in $(\beta,t)$ with
\begin{equation}\label{eq:close-height}
        |Z_\beta(t)-H_{\gamma_\beta}(t)|\le\eta
                        \quad\text{if }\gamma_\beta(t)\in\mathcal B .
\end{equation}
Then for two distinct parameters the paths
$(\gamma_\beta,Z_\beta)$ meet in $\mathcal B\times\R$ at a common
time. Also $\eta$ can be chosen so that each path in $\mathcal U$
of cost at most $\eta$ has distance less than $r/2$ from $E$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:rigid}(2) proves the last assertion and allows us
to assume all the paths arbitrarily close to $E$. We construct
two continuous times identifying a visit and then apply
Lemma~\ref{lem:timing} on a subinterval of the parameter range.

\noindent\textbf{Step 1. Two crossings of a fixed label.}
Extend $\sigma_\gamma$ by zero outside $[0,\Theta]$ and set
\[
   d=\frac{q}{100S},\qquad
   m_\gamma(t)=\frac{1}{2d}\int_{t-d}^{t+d}\sigma_\gamma(\tau)\dd\tau .
\]
The map to $m_\gamma$ is continuous in $C^1$ since
$2d m_\gamma'(t)=\sigma_\gamma(t+d)-\sigma_\gamma(t-d)$.
For each component
$(l,r')$ of $\{m_\gamma>1/2\}$ consider the maximum
\begin{equation}\label{eq:marker}
            s_\gamma(l,r')=\max_{[l,r']}\sigma_\gamma.
\end{equation}
We retain components with this number at least 1.
For an ideal path in $E$, a visit with label at least $9/10$
has exactly one crossing of $1/2$ by $m_\gamma$ on the outward
boundary and one on the return.
On both portions with $0.4\le s\le0.6$ the average is exactly
$s$, affine of slope $S/q$ or $-S/q$. Between the two portions
the average exceeds $1/2$, since in a time $d$ the label changes
by at most $1/100$.

For paths sufficiently close to $E$, every retained component
has simple endpoints, and these endpoints are uniformly close
to the two crossings of a single visit of a nearby ideal path.
Indeed at a point attaining the maximum in \eqref{eq:marker}
the ideal parameter exceeds $9/10$ if the error in $\sigma$ is
less than $1/10$. On the two portions just described the averaged
function is $C^1$ close to the ideal one. For instance, a uniform
error below $10^{-3}$ in $\sigma$ gives an error below
$10^{-3}/d=S/(10q)$ in $m_\gamma'$, compared with the ideal slope
of magnitude $S/q$. There is one crossing on each portion,
with the derivative bounded away from zero,
and the entire intervening part lies above the level. In particular
the length of each retained component is bounded below by a
positive constant depending only on this disk, and both endpoints
stay away from times $0$ and $\Theta$. Its maximum in \eqref{eq:marker}
approximates the ideal label uniformly as the distance to $E$
tends to zero.

At the final parameter the encounter with $\operatorname{supp}R$
lies in such a component of maximum greater than $S-1$. Indeed
all lifts of the support in $D$ have $s>S-1/2$, so the parameter
of a nearby ideal path at the time of contact exceeds $S-3/4$
by compactness.

Follow the two endpoints of this component backwards in $\beta$
as long as its maximum exceeds 1. Simple crossings persist
uniquely and continuously for nearby parameters. The maximum
in \eqref{eq:marker} is continuous as well, by uniform continuity
on a moving closed interval. At a limiting parameter choose one
nearby ideal path, taking the approximation error small enough
that the same ideal path works on a parameter neighborhood.
It has only finitely many visits of label greater than $9/10$,
since each takes at least $1.8q/S$. The endpoints of the
component being followed must stay in the two crossing intervals
of one fixed such visit throughout a sufficiently short one-sided
neighborhood. Indeed these intervals for distinct visits are
disjoint, and the endpoints vary continuously. Thus they have
limits, the unique crossings on these intervals at the limiting
parameter, with no intervening contact with $1/2$. The limiting
maximum is at least 1. The component continues unless this maximum
equals 1.
At $\beta=0$ the path is constant. Thus on some closed parameter
interval we have continuous endpoints and a continuous maximum
$s(\beta)$ going from 1 to a value greater than $S-1$.

\noindent\textbf{Step 2. Samples along the rays.}
On disjoint successive subintervals $U_i$ of this parameter
interval the offsets $r_i(\beta)=s(\beta)-s_i$ go from
$-3a_*$ to $3a_*$ within this range. Take the first hit of
each upper endpoint and the last hit of the corresponding lower
endpoint before it. Write $l(\beta)$ for the earlier of the
two times at which $m_{\gamma_\beta}$ crosses $1/2$ at the
ends of the component followed in Step 1. On $U_i$ set
\begin{equation}\label{eq:sample-time}
 A_i(\beta)=l(\beta)+\frac{q}{S}(s(\beta)-1/2)
             +\int_{a(s(\beta))}^0\omega(s(\beta),x)\dd x .
\end{equation}
For an ideal excursion this is exactly the time it passes $x=0$
on the ray. At time $A_i(\beta)+T_i(x)$ its coordinates
$(x,\theta-\pi,H)$ are $Q_i(r_i(\beta),x)$ for every $x\in I$.

For the actual paths these sampling times remain in $[0,\Theta]$ and
the sampled points remain inside the disk and the common annular
chart, for sufficiently small $\eta$. Indeed the ideal rays in
question have $a(s)\le-3/2$ and $b(s)\ge3/2$. Since $\omega\ge q$,
both ends of $I$ are at least $q$ units of travel time from
the corresponding ends of the ray. By Step 1 the label and
the first crossing time
differ uniformly little from those of a nearby ideal visit. Hence
the same holds for \eqref{eq:sample-time}, by continuity on a
compact set. The speed bound and continuity of $\gamma\mapsto
H_\gamma$ give a uniformly small error in all three coordinates
at these times. Using \eqref{eq:close-height} as well, we obtain
\eqref{eq:sample} with the fixed tolerance $\mu$ by taking
$\eta$ small. All the samples are continuous in $(\beta,x)$,
so Lemma~\ref{lem:timing} gives the required meeting. The
parameter intervals for different groups are disjoint.
\end{proof}

\section{The three-dimensional counterexample}\label{sec:space}

A single disk gives an obstruction only up to a fixed cost tolerance.
We put infinitely many disks near the equilibrium. The order in
which their weights are chosen will allow us to apply the obstruction
at first contact with a reward support in a finite list of disks.

\subsection{Scales and smoothness}

For $k\ge1$ use Sections~\ref{sec:timing}--\ref{sec:disk} with
\[
                  q_k=2^{-k}/100,\qquad \Theta_k=k .
\]
Thus the available times for comparison tend to infinity, while
the times needed to perform the excursions are summable.
Denote the local functions by $L^{(k)},R^{(k)}$.
Place a copy of each local disk in the $p$-plane by a similarity
\[
       \Psi_k(P)=c_k+\lambda_k O_k P,\qquad \lambda_k>0 ,
\]
where $O_k$ is a rotation and $P$ here denotes a local planar
point. Choose $|c_k|=q_k^2$ in directions lying in mutually
disjoint open angular sectors, for instance with angles $2^{-k}$
and half widths $2^{-k-3}$ in radians. Choose $O_k$ so the
image $o_k$ of $o$ faces the origin. For sufficiently small
$\lambda_k$ the closed copies are inside their respective sectors
and avoid the origin. The segment from zero to $o_k$ meets
none of the open disks. We further decrease $\lambda_k$ so
the physical speeds on all prescribed excursions in that disk
are at most $q_k$. This is possible by the finite speed bound
following \eqref{eq:duration}. Write $\mathcal B_k=\Psi_k(\mathcal B)$
and
\begin{equation}\label{eq:scaled}
 \begin{split}
      L_k(p,u)&=L^{(k)}(\Psi_k^{-1}p,\lambda_k^{-1}O_k^{-1}u),\\
      R_k(p)&=R^{(k)}(\Psi_k^{-1}p).
 \end{split}
\end{equation}
Apply Section~\ref{sec:rigidity} to the local copy with
$e=\Psi_k^{-1}(0)$ and $V=1/\lambda_k$. This fixes
$E_k,\mathcal U_k,r_k,\eta_k$ of Lemmas~\ref{lem:rigid}
and \ref{lem:select}. In particular all these choices precede
the choice of the coefficients in
\begin{equation}\label{eq:series}
                \mathcal L(p,u)=\sum_{k=1}^\infty
                       d_k\big(L_k(p,u)-R_k(p)\big).
\end{equation}

Choose $d_k>0$ successively so that the $C^k$ norm of the
$k$th summand on $|p|,|u|\le k$ is less than $2^{-k}$, and
\begin{equation}\label{eq:tail}
 \Delta_K:=\sum_{k>K} d_k\sup_{p,\,|u|\le1}|L_k(p,u)-R_k(p)|
       < \frac{1}{4K}\min_{1\le j\le K}d_j\eta_j
                         \qquad(K\ge1),\qquad \Delta_K\to0 .
\end{equation}
For example, bound each weighted supremum for $k>1$ by
$2^{-k-2}k^{-1}\min(1,\min_{j<k}d_j\eta_j)$. The suprema are finite
by compact spatial support. Thus $\mathcal L$ is smooth and
all its derivatives vanish at every $(0,u)$, since the same is
true termwise. The system \eqref{eq:model} is smooth on the full
state and control space and vanishes at zero for zero control.
At the origin $\partial_{u_1}f$, $\partial_{u_2}f$ and
$\partial_w^2 f$ are $(1,0,0),(0,1,0),(0,0,2)$, respectively.
This proves \eqref{eq:jet}.

\subsection{The continuous choice of null controls}

We verify Definition~\ref{def:null} directly. A useful feature of
\eqref{eq:model} is that the same planar control gives the same
change of height at every starting height. For each $k$ we construct
a continuous $L^1$ family of controls, with parameter $\alpha\in[0,1]$,
over a slot of length $14q_k$, starting from $p=0$ and returning
there. Its norm is at most $q_k$ and $w=0$.

For $\alpha\le1/2$ travel on the free segment to $2\alpha o_k$
in time $q_k$, wait, then return in time $q_k$. For
$\alpha\ge1/2$ travel to $o_k$ in time $q_k$, make a prescribed
excursion in the copy of the disk, wait at $o_k$ and return in
the last $q_k$ units of time. Use the label $(2\alpha-1)s^*_k$,
where $s^*_k$ is chosen to pass through a point of positive
$R^{(k)}$. The bound \eqref{eq:duration} leaves time for the
excursion and the approach speed is at most $|c_k|/q_k=q_k$.
The control is zero for $\alpha=0$. The continuity in $L^1$
follows from the velocity continuity after \eqref{eq:duration},
also at $\alpha=1/2$ since the excursion duration tends to zero.
The height change is $-G_k(\alpha)$ for a continuous
$G_k\ge0$ with $G_k(1)>0$. This follows from the zero integral
of $L_k$, the reward and the free exterior.

Fix $T>0$. Starting at $(p,z)$, first use $u=-3p/T$, $w=0$ for
time $T/3$, with $p$ in this formula frozen at the initial
value. The position becomes zero and the resulting height
$b=b(p,z)$ is continuous with $b(0,0)=0$. Fix $k_0$ so that
$\sum_{k\ge k_0}14q_k<T/3$, and place the corresponding slots
in order in the middle third. Choose strictly decreasing positive
$B_k\to0$ with $B_k<G_k(1)$, $k\ge k_0$.
For $0<b\le B_{k_0}$ use continuous piecewise linear parameters
$\alpha_k(b)$, equal to one on $[B_{k+1},B_k]$, zero below
$B_{k+2}$ and, for $k>k_0$, zero above $B_{k-1}$, with linear
transitions on the intervening intervals. For $b\le0$ all
parameters are zero. Use zero control in unused time. Then
\[
                G(b)=\sum_{k\ge k_0}G_k(\alpha_k(b))\ge b .
\]
At most three slots are active. At $b=0$ continuity in $L^1$
and convergence of the sup norm to zero follow since the active
indices tend to infinity as $b\downarrow0$. Also $G(b)\to0$ by
the vanishing amplitudes, continuity of $\mathcal L$ and uniform
convergence of the planar paths to zero. Away from zero only
finitely many terms occur locally.

In the final third use $u=0$ and the constant control
$w=\sqrt{3(G(b)-b)/T}$. Since $\mathcal L(0,0)=0$, this gives
the endpoint $(0,0)$. These bounded controls determine unique
solutions on $[0,T]$ by direct integration of \eqref{eq:model}.
The whole assignment is continuous in $L^1$ on a small closed
state ball and has sup norm tending to zero at the origin.
Precomposition with the radial retraction onto the ball gives
the required globally defined continuous choice.

\subsection{A meeting before the prescribed terminal time}

As the initial height increases, we compare the costs up to
first contact with a reward support in a finite list of disks.
The comparison allows small terminal errors. In the next
statement continuity of a family refers to the trajectories in
the uniform norm. The controls need only be measurable and give
the indicated solutions.

\begin{proposition}\label{prop:meeting}
Fix $T,\rho>0$ and an integer $j_0\ge\max(1,T)$.
There is $\delta>0$ with the following property. Consider
a continuous family $(p_b,z_b)$ of solutions of \eqref{eq:model}
on $[0,T]$ starting at $(0,b)$, $0\le b\le\rho$, stationary
for $b=0$, and satisfying
\begin{equation}\label{eq:terminal-error}
 \begin{gathered}
       |u_b|\le1\quad\text{a.e.},\qquad
       p_b([0,T])\cap\mathcal B_j=\varnothing\quad(j<j_0),\\
                          |(p_b(T),z_b(T))|\le\delta .
 \end{gathered}
\end{equation}
Two members with different initial heights pass through the same
state at the same time in $(0,T)$ in some $\mathcal B_k\times\R$,
$k\ge j_0$.
\end{proposition}

\begin{proof}
Choose $K\ge j_0$ with $T\Delta_K<\rho/4$ and let
$\mathcal I=\{j_0,\ldots,K\}$. By \eqref{eq:tail} we can take
$\delta>0$ so small that
\begin{equation}\label{eq:small-terminal}
    \delta+2T\Delta_K<\min\{\rho,\min_{k\in\mathcal I} d_k\eta_k\},
      \qquad \overline B_\delta\cap\mathcal B_k=\varnothing
                     \quad(k\in\mathcal I)
\end{equation}
in the position plane. For each $k\in\mathcal I$, put
\[
  \gamma_{k,b}(t)=\Psi_k^{-1}p_b(\min(t,T)),\qquad 0\le t\le k .
\]
These paths belong to the local path space of Section~\ref{sec:rigidity},
since $|u_b|\le1$ and the terminal positions are outside the disk.
Extension by a constant adds no visits or cost. The paths depend
continuously on $b$, and $\gamma_{k,0}$ is constant.

For increasing $b$ consider the first occurrence, in any
$k\in\mathcal I$, of either of the conditions
\begin{equation}\label{eq:event}
     \operatorname{dist}(\gamma_{k,b},E_k)=r_k,\qquad
     p_b([0,T])\cap\operatorname{supp} R_k\ne\varnothing .
\end{equation}
These are closed conditions absent at zero. Up to and including
the first occurrence all $\gamma_{k,b}$ lie in $\mathcal U_k$
and all $R_k(p_b(t))$ for $k\in\mathcal I$ vanish. The latter
holds also at the first parameter by continuity from below.
In the absence of an occurrence use the entire interval $[0,\rho]$.
By \eqref{eq:terminal-error} the disks with $j<j_0$ contribute
nothing. The terminal height identity and \eqref{eq:prefix} give
\begin{equation}\label{eq:aggregate}
     b+\int_0^T w_b^2\dd t+
             \sum_{k\in\mathcal I}d_k\int_0^T L_k(p_b,u_b)\dd t
           \le\delta+T\Delta_K ,
\end{equation}
where each term on the left is nonnegative. In fact the partial
integral for each disk minus its lifted height is nondecreasing,
with the height zero at the start and end. Thus there must be
an occurrence, since $b=\rho$ would contradict
\eqref{eq:aggregate}. By \eqref{eq:small-terminal} and
Lemma~\ref{lem:select}, each distance is less than $r_k/2$.
Hence for some $k\in\mathcal I$ the second condition in
\eqref{eq:event} holds at the first parameter $b_*$.

Fix this $k$. If $p_b(t)\in\mathcal B_k$ and $b\le b_*$,
the paths for all the other disks in $\mathcal I$ are outside
their open disks at time $t$. Hence for $j\in\mathcal I$,
$j\ne k$, the partial integrals of $L_j$ lie between zero and
their respective full integrals, by Lemma~\ref{lem:rigid}(1).
For $k$ the same is true after subtracting
$H_{\gamma_{k,b}}(t)$ from the partial integral. Using
\eqref{eq:aggregate} and bounding the partial integral of the
tail by $T\Delta_K$ gives
\[
       -T\Delta_K\le z_b(t)-d_k H_{\gamma_{k,b}}(t)
                              \le \delta+2T\Delta_K .
\]
Apply Lemma~\ref{lem:select} with $\beta=b$ and
$Z_b(t)=z_b(\min(t,T))/d_k$. Both smallness requirements
follow from \eqref{eq:small-terminal} and \eqref{eq:aggregate}.
The meeting occurs in the open disk, hence strictly between
zero and $T$ in physical time.
\end{proof}

In particular, every family steering $(0,b)$ to zero as described
in Section~\ref{sec:intro} has such a meeting. Indeed we may
restrict to a shorter interval of heights to avoid the finitely
many closed disks with $j<j_0$, by continuity at the stationary
member. We now use the tolerance in Proposition~\ref{prop:meeting}
to dispense with uniqueness of the proposed closed-loop system.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:space}]
Suppose a continuous law as in Theorem~\ref{thm:space} exists.
Fix $j_0\ge\max(1,T)$ integral. Choose a small closed state ball
whose projection misses the first $j_0-1$ closed disks and
on which the feedback norm is less than $1/2$ throughout $[0,T]$.
After decreasing $\rho>0$, every solution from $(0,b)$,
$0\le b\le\rho$, stays in the concentric ball of half the radius.
We use the uniform estimate in the proof of
Proposition~\ref{prop:compress} with fixed starting time. It
requires only the first property in Theorem~\ref{thm:space}.

Approximate the law uniformly on this cylinder by smooth laws
vanishing at zero, for example by mollification after constant
extension in time and subtraction of the value at zero.
For all sufficiently close approximations the resulting solutions
from the same segment exist through $T$, stay in the chosen ball
and have terminal norm at most the $\delta$ of
Proposition~\ref{prop:meeting}. Otherwise, by the stopped compactness
argument in the proof of Proposition~\ref{prop:compress}, some
limiting solution would reach the boundary of the ball or fail
to end at zero.
Here we use both assertions for \emph{all} solutions of the proposed
law.

The smooth approximating laws have norm less than one on the
cylinder for sufficiently close approximations. Their solutions
depend continuously on $b$ and the one for $b=0$ is stationary.
Proposition~\ref{prop:meeting} therefore gives an equal-time
meeting for distinct initial heights. This contradicts backward
uniqueness for the smooth approximating field.
\end{proof}

\section*{Use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}